\documentclass[11pt]{article}
\usepackage{research-paper}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newcommand{\peb}{\pi}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\hypersetup{
  pdftitle={A 22-vertex counterexample to the target pebbling conjecture},
  pdfauthor={William Lundberg},
  pdfsubject={Target pebbling on graphs and formal verification in Lean 4},
  pdfkeywords={graph pebbling, Target Pebbling Conjecture, Strong Target Conjecture, target distributions, minimum order, formal verification, MSC 2020 05C57, 05C35, 68V20}
}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,decorations.pathreplacing,shapes.geometric}

\definecolor{TPink}{HTML}{223850}
\definecolor{TPteal}{HTML}{00675E}
\definecolor{TPochre}{HTML}{954312}
\definecolor{TPred}{HTML}{962A41}

\definecolor{Jink}{HTML}{183C78}
\definecolor{Jsite}{HTML}{2553A2}
\definecolor{Jedge}{HTML}{829BD0}
\definecolor{Jlight}{HTML}{A6B7D9}
\definecolor{Jgoal}{HTML}{C74A1B}
\tikzset{
  site/.style={circle,minimum size=6.9mm,inner sep=0pt,font=\small,
               draw=Jsite,fill=Jsite,text=white,line width=.65pt},
  target/.style={site,draw=Jgoal,fill=Jgoal,minimum size=7.6mm},
  fhead/.style={font=\small\scshape,text=Jink},
  ftext/.style={font=\small,text=TPink},
  flow/.style={-{Stealth[length=2.15mm,width=1.65mm]},line width=.85pt,
               shorten >=.65pt,shorten <=.65pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{A 22-vertex counterexample to the target pebbling conjecture}
\author{William Lundberg\thanks{Independent Researcher, Sweden. Email: \href{mailto:wiam.lund@gmail.com}{\texttt{wiam.lund@gmail.com}}.}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We construct a graph on $22$ vertices with $45$ edges and diameter four. Every configuration of $47$ pebbles can deliver two pebbles to any prescribed vertex, yet $48$ are needed to guarantee one at each end of a particular edge. This gives a smaller counterexample to the Target Pebbling Conjecture and its strong form. The $t$-fold pebbling number is $16t+15$ for every $t\ge1$. The split across this edge is the only target harder than every stack of the same size. For the ordinary conjecture at any demand and for both conjectures at demand two, the minimum order of a counterexample lies between $12$ and $22$. In each problem the minimum diameter is three or four. We prove the ordinary conjecture at diameter at most two and give criteria for diameter three. A $142$-vertex graph satisfies the strong inequality at demand two but fails the ordinary inequality at demand three. We formalize these results in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

A single pebbling configuration can offer two ways of spending the same four pairs of pebbles. One pairing sends two pebbles to $X$, and the other sends two to $Y$. What can prevent us from sending one to each? On the graph studied here, using either half of the first pairing destroys \emph{both} halves of the second. The difficulty is to show that this conflict persists under every possible sequence of moves, including those that leave the shortest paths.

We play on finite, nonempty, connected, simple undirected graphs. A configuration, or stock, $C$ assigns a nonnegative integer $C(v)$ to each vertex $v$. Its size is $|C|=\sum_v C(v)$. A pebbling move takes two pebbles from one vertex and puts one on a neighbor. A target $D$ is a configuration of requests. We say that $C$ solves $D$ if some sequence of moves produces a configuration at least $D$ coordinatewise. We write $e_v$ for a single pebble at $v$.

The \emph{price} $\peb(G,D)$ of $D$ is the least size at which every configuration solves it. Additional pebbles may be ignored, so the same guarantee holds at every larger size. For $t\ge1$ put
\[
  \peb_t(G)=\max_{v\in V(G)}\peb(G,t e_v),
  \qquad
  \peb(G,t)=\max_{|D|=t}\peb(G,D).
\]
We call $t e_v$ a \emph{stack}, $2e_v$ a \emph{double stack} and $e_u+e_v$ with $u\ne v$ a \emph{split}. The Target Pebbling Conjecture of Herscovici, Hester and Hurlbert~\cite[Conj.~3.1]{HHH2013} asserts that $\peb(G,t)=\peb_t(G)$. Its strong form asks that
\begin{equation}\label{eq:strong}
  \peb(G,D)\le \peb_t(G)-s(D)+1,\qquad
  s(D)=|\{v:D(v)>0\}|,\quad |D|=t.
\end{equation}
See~\cite[Conjs.~2 and~3]{AlconHurlbert2023} and~\cite[Conjs.~9 and~10]{AdautoBBH2026} for the weak and strong formulations, in that order. We call the weak inequality $\peb(G,D)\le\peb_t(G)$ \emph{ordinary}.

The ordinary inequality holds for cubes, trees and cycles~\cite[Thms.~3.4--3.5]{HHH2013}, and for $2$-paths and Kneser graphs $K(m,2)$ with $m\ge5$~\cite[Thms.~9 and~20]{HS}. Trees and powers of paths, including complete graphs, satisfy the strong inequality~\cite[Thms.~4--5]{AlconHurlbert2023}. For two-target prices on standard graphs see~\cite{LLD}.

Our earlier example~\cite{Lundberg2026} has $92$ vertices and diameter ten. There a split may fail with $2{,}160$ pebbles, although $2{,}159$ suffice for any double stack. In the $340$-vertex graph of Appozai~\cite{AppozaiGates}, five long paths feed gates indexed by triples and the terminals are nonadjacent. Here four gates each receive two lanes. A fifth connects the remaining lane to both adjacent terminals. The obstruction comes from the same conflict between rows and columns as in our earlier construction.

The order of the quantifiers matters. For a fixed starting configuration, the ability to reach each stack separately need not imply the ability to meet every target of the same size. Modi~\cite{Modi} studies this pointwise question. A violation of the ordinary inequality requires more. The size of a failing configuration must already suffice for \emph{every} configuration to reach \emph{each} stack.

\begin{theorem}\label{thm:graph}
The graph $G$ of Section~\ref{sec:graph} has $22$ vertices, $45$ edges and diameter four. For adjacent vertices $X=20$ and $Y=21$ we have
\[
   \peb_2(G)=47,\qquad \peb(G,e_X+e_Y)=48.
\]
Thus $G$ violates both the ordinary inequality and~\eqref{eq:strong}.
\end{theorem}

\begin{theorem}\label{thm:profile}
On $G$, for every positive integer $t$,
\[
   \peb(G,t e_1)=\peb_t(G)=16t+15,\qquad
   \peb(G,t)=
   \begin{cases}
     48&\text{if }t=2,\\
     16t+15&\text{otherwise}.
   \end{cases}
\]
The only nonzero target $D$ satisfying $\peb(G,D)>\peb_{|D|}(G)$ is $D_*=e_X+e_Y$.
\end{theorem}

Theorem~\ref{thm:profile} classifies ordinary failures. A split that ties the hardest double stack violates only~\eqref{eq:strong}. We do not classify all such ties.

Let $n_{\mathrm{any}}$ be the least order of a graph violating the ordinary inequality for some positive demand, and $n_2$ the corresponding minimum when $t=2$. Write $n_2^{\mathrm{s}}$ for the least order of a graph violating~\eqref{eq:strong} at demand two.

\begin{theorem}\label{thm:order}
The minimum orders satisfy
\[
                    12\le n_{\mathrm{any}}\le n_2\le22.
\]
\end{theorem}

Theorem~\ref{thm:strong-orders} gives $12\le n_2^{\mathrm{s}}\le n_2\le22$. The minimum diameter in each problem is three or four. Theorem~\ref{thm:two} proves the ordinary inequality at every demand for graphs of diameter at most two, and Proposition~\ref{prop:ten-diameter} proves the strong inequality there at demand two.

Sections~\ref{sec:graph}--\ref{sec:all} establish the exact prices on $G$. Section~\ref{sec:order} proves Theorem~\ref{thm:order}. Section~\ref{sec:cutoff} reduces the ordinary minimum-order problem to orders $12$ through $21$ and demands at most $114$.

After the strong order bound, we ask when a failure in diameter three forces one at demand two. When $\peb_2(H)\le18$ and $\diam H=3$, checking the ordinary inequality at demand two suffices for all demands (Theorem~\ref{thm:eighteen}). The $142$-vertex graph of Section~\ref{sec:separate} shows why this reduction cannot hold for arbitrary graphs. Section~\ref{sec:verify} describes the formal verification.

\section{Five paths and two pairings}\label{sec:graph}

Figure~\ref{fig:graph} shows the entire graph. The vertices are the integers from $0$ to $21$. For $0\le i\le4$, \emph{lane $i$} is the path
\[
                       i\,\text{---}\,(5+i)\,\text{---}\,(10+i).
\]
We call its last vertex a relay. The next five vertices, $15$ through $19$, are gates. The remaining vertices are the terminals $X$ and $Y$. Table~\ref{tab:edges} specifies all the edges other than the ten lane edges. Each pair denotes an undirected edge.

Number the levels from zero at the sources to four at the terminals. Edges change level by at most one. Each source reaches each terminal in four steps, necessarily shortest. Starting with $B_0(v)=\{v\}$ and iterating $B_{j+1}(v)=B_j(v)\cup\bigcup_{u\in B_j(v)}N(u)$ gives $B_4(v)=V(G)$ for all $v$. 

\begin{table}[H]
\centering\small
\caption{The remaining $35$ edges of $G$. A row $v$ in the second block joins $v$ to each vertex listed.}\label{tab:edges}
\begin{tabular}{@{}ll@{}}
\toprule
Level & Edges within the level\\
\midrule
Sources & $(0,2),(0,4),(2,4)$\\
Middle & $(5,9),(6,7),(6,9),(7,8),(7,9),(8,9)$\\
Relays & $(10,13),(11,14),(13,14)$\\
Gates & $(15,18),(15,19),(16,17),(16,19),(17,18),(17,19),(18,19)$\\
Terminals & $(20,21)$\\
\midrule
Gate & Neighbors outside the gate level\\
\midrule
$15$ & $10,12,X$\\
$16$ & $13,14,X$\\
$17$ & $10,14,Y$\\
$18$ & $12,13,Y$\\
$19$ & $11,X,Y$\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.673pt,y=-.673pt,line cap=round,line join=round]
\definecolor{Jlane}{HTML}{5275B0}
\definecolor{Jrim}{HTML}{6484BB}
\definecolor{Jfeed}{HTML}{7593C9}
\definecolor{Jtip}{HTML}{688BC6}
\begin{scope}[x=.512pt,y=-.512pt,
  levelEdge/.style={draw=Jedge,line width=.845pt},
  gateEdge/.style={draw=Jfeed,line width=.922pt},
  sourceEdge/.style={draw=Jrim,line width=1.024pt},
  terminalEdge/.style={draw=Jtip,line width=.947pt},
  laneEdge/.style={draw=Jlane,line width=1.254pt},
  targetEdge/.style={draw=Jgoal,line width=1.843pt},
  every node/.style={inner sep=0pt,outer sep=0pt}]
\foreach \i/\x/\y in {
  0/-203.374/279.92,
  1/179.862/247.559,
  2/-329.066/-106.92,
  3/0/-306,
  4/329.066/-106.92,
  5/-259.15/50.374,
  6/-32.174/262.032,
  7/-127.99/-230.9,
  8/180.048/-193.077,
  9/239.265/111.571,
  10/-151.741/-114.345,
  11/-155.639/108.98,
  12/61.858/-179.649,
  13/189.971/3.316,
  14/55.551/181.698,
  15/-34.919/-107.469,
  16/-34.919/107.469,
  17/91.419/66.42,
  18/91.419/-66.42,
  19/-113/0,
  20/-40/0,
  21/40/0}
  \coordinate (v\i) at (\x,\y);
\draw[levelEdge] (v5) .. controls (-82.608,-13.958) and (62.723,175.903) .. (v9);
\draw[levelEdge] (v6) .. controls (-78.9,100.596) and (-278.436,-31.137) .. (v7);
\draw[levelEdge] (v6) .. controls (81.977,276.048) and (190.661,215.803) .. (v9);
\draw[levelEdge] (v7) .. controls (-27.402,-286.656) and (95.936,-271.512) .. (v8);
\draw[levelEdge] (v7) .. controls (4.703,-127.76) and (243.561,-138.47) .. (v9);
\draw[levelEdge] (v8) .. controls (264.159,-114.643) and (287.869,7.339) .. (v9);
\draw[levelEdge] (v10) .. controls (-65.683,5.747) and (88.225,-71.215) .. (v13);
\draw[levelEdge] (v11) .. controls (-108.164,176.781) and (-23.603,205.898) .. (v14);
\draw[levelEdge] (v13) .. controls (188.527,86.074) and (134.704,157.498) .. (v14);
\draw[levelEdge] (v15) .. controls (11.898,-122.681) and (62.484,-106.245) .. (v18);
\draw[levelEdge] (v15) .. controls (-81.736,-92.258) and (-113,-49.227) .. (v19);
\draw[levelEdge] (v16) .. controls (11.898,122.681) and (62.484,106.245) .. (v17);
\draw[levelEdge] (v16) .. controls (-81.736,92.258) and (-113,49.227) .. (v19);
\draw[levelEdge] (v17) .. controls (120.354,26.595) and (120.354,-26.595) .. (v18);
\draw[levelEdge] (v17) .. controls (14.423,71.536) and (-53.716,49.396) .. (v19);
\draw[levelEdge] (v18) .. controls (21.287,-50.412) and (-69.436,-97.775) .. (v19);
\draw[gateEdge] (v10) .. controls (-112.8,-112.053) and (-73.86,-109.761) .. (v15);
\draw[gateEdge] (v10) .. controls (44.399,-208.902) and (63.993,-65.972) .. (v17);
\draw[gateEdge] (v11) .. controls (-163.222,64.125) and (-149.009,27.799) .. (v19);
\draw[gateEdge] (v12) .. controls (24.787,-162.041) and (-7.472,-137.981) .. (v15);
\draw[gateEdge] (v12) .. controls (86.809,-145.847) and (96.662,-108.104) .. (v18);
\draw[gateEdge] (v13) .. controls (101.121,8.048) and (26.157,42.766) .. (v16);
\draw[gateEdge] (v13) .. controls (171.067,-39.64) and (138.217,-62.885) .. (v18);
\draw[gateEdge] (v14) .. controls (20.446,162.986) and (-9.711,138.244) .. (v16);
\draw[gateEdge] (v14) .. controls (75.192,145.663) and (87.148,107.237) .. (v17);
\draw[sourceEdge] (v0) .. controls (-325.316,191.323) and (-375.644,36.432) .. (v2);
\draw[sourceEdge] (v0) .. controls (-81.431,368.516) and (81.431,368.516) .. (203.374,279.92)
   .. controls (325.316,191.323) and (375.644,36.432) .. (v4);
\draw[sourceEdge] (v2) .. controls (-282.488,-250.272) and (-150.729,-346) .. (0,-346)
   .. controls (150.729,-346) and (282.488,-250.272) .. (v4);
\draw[terminalEdge] (v15) .. controls (-57.922,-72.654) and (-59.616,-36.831) .. (v20);
\draw[terminalEdge] (v16) .. controls (-57.922,72.654) and (-59.616,36.831) .. (v20);
\draw[terminalEdge] (v17) .. controls (78.497,41.015) and (61.357,18.875) .. (v21);
\draw[terminalEdge] (v18) .. controls (77.442,-41.831) and (60.303,-19.691) .. (v21);
\draw[terminalEdge] (v19) .. controls (-88.667,0) and (-64.333,0) .. (v20);
\draw[terminalEdge] (v19) .. controls (-62,-40) and (-11,-40) .. (v21);
\draw[laneEdge] (v0) .. controls (-251.851,193.493) and (-285.728,125.51) .. (v5);
\draw[laneEdge] (v1) .. controls (99.255,272.058) and (32.763,296.765) .. (v6);
\draw[laneEdge] (v2) .. controls (-261.849,-179.731) and (-207.662,-232.958) .. (v7);
\draw[laneEdge] (v3) .. controls (79.612,-278.44) and (147.928,-259.345) .. (v8);
\draw[laneEdge] (v4) .. controls (317.484,-8.505) and (304.932,66.407) .. (v9);
\draw[laneEdge] (v5) .. controls (-248.597,-29.784) and (-205.437,-85.714) .. (v10);
\draw[laneEdge] (v6) .. controls (-105.147,227.226) and (-145.003,168.895) .. (v11);
\draw[laneEdge] (v7) .. controls (-48.494,-245.634) and (18.036,-221.869) .. (v12);
\draw[laneEdge] (v8) .. controls (218.626,-122.026) and (216.584,-51.408) .. (v13);
\draw[laneEdge] (v9) .. controls (183.613,170.218) and (115.82,190.097) .. (v14);
\draw[targetEdge] (v20) .. controls (-13.333,0) and (13.333,0) .. (v21);
\foreach \i in {0,...,4}
  \draw[fill=white,draw=Jink,line width=1.843pt] (v\i) circle[radius=5.12pt];
\foreach \i in {5,...,19}
  \draw[fill=Jsite,draw=white,line width=1.024pt] (v\i) circle[radius=4.864pt];
\foreach \i in {20,21}
  \draw[fill=Jgoal,draw=white,line width=1.024pt] (v\i) circle[radius=6.656pt];
\foreach \i/\x/\y in {
  0/-222.186/298.733,
  1/205.293/249.784,
  2/-353.479/-115.806,
  3/-18.813/-324.813,
  4/353.479/-115.806,
  5/-282.509/61.266,
  6/-34.478/288.372,
  7/-132.603/-257.063,
  8/198.507/-211.536,
  9/262.625/122.464,
  10/-146.086/-146.417,
  11/-182.434/127.742,
  12/70.343/-211.315,
  13/162.045/26.749,
  14/64.036/213.364,
  15/-5.665/-90.58,
  16/-43.404/139.136,
  17/118.214/85.182,
  18/121.378/-80.39,
  19/-142.959/-13.97}
  \node[text=Jink,font=\large] at (\x,\y) {\i};
\node[font=\Large] at (-20.421,27.962) {$X$};
\node[font=\Large] at (20.421,27.962) {$Y$};
\end{scope}
\pgfresetboundingbox
\path[use as bounding box] (-272,-273) rectangle (272,273);
\end{tikzpicture}
\caption{The $22$ vertices and $45$ edges of $G$. Vertices $0$--$4$ are sources, $5$--$9$ are middle vertices, $10$--$14$ are relays, and $15$--$19$ are gates. In the $47$-pebble configuration $C$ of~\eqref{eq:boards}, the open circles $0,1,2,3,4$ carry $11,11,7,11,7$ pebbles, respectively. Darker blue curves trace the five two-edge lanes. The target $D_*$ requires one pebble at $X=20$ and one at $Y=21$. Only circles are vertices.}\label{fig:graph}
\end{figure}

Consider the two configurations supported on the sources, in numerical order,
\begin{equation}\label{eq:boards}
    C=(11,11,7,11,7),\qquad C'=(11,11,0,11,13).
\end{equation}
We first exhibit the choice available to $C$. Move once from $0$ to $2$. Make $4,2,4,4,3$ moves from the five sources to the next vertices of their lanes, respectively. Move once from $6$ to $9$. The vertices $5,7,8,9$ now have four pebbles each. Pushing these forward leaves two pebbles at each of $10,12,13,14$.

For $X$, send one pebble from each of $10,12$ to $15$ and one from each of $13,14$ to $16$. Each gate can send one pebble to $X$. For $Y$, pair $10,14$ at $17$ and $12,13$ at $18$ instead. Figure~\ref{fig:pair} displays the conflict.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,
  through/.style={rounded corners=2pt,minimum width=7.4mm,minimum height=5.8mm,inner sep=1pt,fill=white,line width=.8pt,font=\small},
  strip/.style={rounded corners=5pt,draw=none}]
\foreach \y in {-1.06,1.06}
 \fill[strip,fill=TPteal!8] (-2.97,\y-.45) rectangle (2.97,\y+.45);
\foreach \x in {4.68,9.64}
 \fill[strip,fill=TPochre!9] (\x-.47,-1.55) rectangle (\x+.47,1.55);
\node[fhead,text=TPteal] at (0,1.98) {Rows to $X$};
\node[fhead,text=TPochre] at (7.16,1.98) {Columns to $Y$};
\foreach \shift/\dest in {0/X,7.16/Y}{
 \begin{scope}[xshift=\shift cm]
 \foreach \i/\x/\y in {10/-2.48/1.06,12/2.48/1.06,14/-2.48/-1.06,13/2.48/-1.06}
  \node[site] (\dest\i) at (\x,\y) {$\i$};
 \node[target] (\dest) at (0,0) {$\dest$};
 \end{scope}}
\foreach \i/\x/\y/\a/\b/\d/\clr in {15/0/1.06/10/12/X/TPteal,16/0/-1.06/14/13/X/TPteal,17/4.68/0/10/14/Y/TPochre,18/9.64/0/12/13/Y/TPochre}{
 \node[through,draw=\clr,text=\clr] (g\i) at (\x,\y) {$\i$};
 \draw[flow,draw=\clr] (\d\a)--(g\i);
 \draw[flow,draw=\clr] (\d\b)--(g\i);
 \draw[flow,draw=\clr] (g\i)--(\d);}
\end{tikzpicture}
\caption{Two ways to spend the same four pairs. Each corner relay starts with two pebbles. Each arrow is one move. Pairing by rows puts two pebbles on $X$, and pairing by columns puts two on $Y$. Every row meets every column.}\label{fig:pair}
\end{figure}

This argument alone says nothing about a sequence that uses gate $19$, sends both pebbles through the same gate, or rearranges pebbles before reaching the relays. We next account for all of these possibilities.

\section{Two obstructions}\label{sec:loss}

\begin{proposition}\label{prop:loss}
The configuration $C$ in~\eqref{eq:boards} fails to solve $D_*$. The configuration $C'$ fails to solve $2e_X$ and also fails to solve $2e_Y$.
\end{proposition}

\begin{proof}
Suppose that one of the three deliveries is possible. Count moves over a successful sequence. Let $d_i$ count moves from relay $10+i$ to a gate, and let $b_i$ count moves in the reverse direction into that relay. Put $q=\sum_i d_i$ and $b=\sum_i b_i$.

\smallskip\noindent\emph{The cost at the gates.}
Give the gates weight one and the terminals weight two, and count only pebbles on these seven vertices. Moves from relays add one, and moves back to relays cost two. If $g$ moves join two gates, $h$ join the terminals, and $u$ go from a terminal to a gate, then
\begin{equation}\label{eq:gates}
                      q\ge 4+2b+g+2h+3u.
\end{equation}
A forward move from a gate to a terminal preserves this weight.

\smallskip\noindent\emph{The cost in the lanes.}
Give the three vertices of a lane weights $1,2,4$ in that order. A forward move in a lane preserves weight. A backward move loses weight. A lateral move at level of weight $\delta$ removes $2\delta$ from its lane and gives $\delta$ to another. We measure the amount transferred by the weight \emph{received}.

Group lanes $2,4$ into a set $R$, with initial weight $M=14$ for $C$ and $M=13$ for $C'$. For $i=0,1,3$ write $I_i$ for the amount transferred from lane $i$ to $R$ and $J_i$ for the amount transferred back. If $z$ is the initial stock of lane $i$, less $8d_i$, plus $4b_i$ and the net change due to exchanges with the other lanes outside $R$, then
\[
             2I_i-J_i\le z.
\]
We seek an upper bound on the net contribution $I_i-2J_i$ to $R$. Define
\[
  f(z)=
  \begin{cases}\floor{z/2}&z\ge0,\\2z&z<0,\end{cases}
  \qquad
  H(z)=2f(\floor{z/2}).
\]
For unrestricted nonnegative integers $I_i,J_i$, the bound is $f(z)$. Indeed, if $z\ge0$, use $I_i\le\floor{(z+J_i)/2}$. If $z<0$, use $J_i\ge2I_i-z$, which gives $I_i-2J_i\le2z-3I_i$. In particular, equality for negative $z$ requires $I_i=0$. Lanes $1,3$ have only even transfers with $R$, so division by two gives the sharper bound $H(z)$ there.

The only lateral edge between lanes outside $R$ is $(10,13)$. Opposite moves along this edge can be canceled in the inequalities, since removing one in each direction increases both residual budgets by four. First set the return counts $b_i$ to zero in the bounds. We will restore them below. Put
\begin{align*}
 P_1(d)&=8d+H(11-8d),\\
 P_{03}(a,c)&=8(a+c)+
 \max_{p\in\{0,4\}}
 \left\{ f(x-2p)+H(y+p),\ f(x+p)+H(y-2p)\right\},
\end{align*}
where $x=11-8a$ and $y=11-8c$. Here $p$ is the amount transferred in the surviving direction. After the first transfer of four the sender's budget is at most three. For $z\le3$ we have $f(z)-f(z-8)\ge11$ and $H(z)-H(z-8)\ge12$. Thus another transfer costs the sender at least eleven, whereas increasing the receiver's budget by four gains at most eight. This proves that $p=0,4$ suffice. The same bound on a gain of four shows that restoring all the $b_i$ outside $R$ adds at most $8\sum_{i\notin R}b_i$, since the bound holds for every fixed transfer before maximizing.

The values needed are
\begin{equation}\label{eq:table}
\begin{array}{c|rrr}
 d&0&1&2\\ \hline
 P_1(d)&4&8&4
\end{array}
\qquad\qquad
\begin{array}{c|rrr}
 P_{03}(a,c)&c=0&c=1&c=2\\ \hline
 a=0&9&13&13\\
 a=1&13&17&13\\
 a=2&14&14&10
\end{array}
\end{equation}
Increasing any argument from two onward decreases the corresponding entry by eight per step. This follows by using the negative branches of $f,H$ even at the largest possible credit of four.

\smallskip\noindent\emph{Equality restrictions.}
Write $I=\sum_{i\notin R} I_i$, $J=\sum_{i\notin R}J_i$ and let $K$ be the amount transferred between the two lanes of $R$. Their total balance gives
\[
  8(d_2+d_4)+K+2J\le M+I+4(b_2+b_4).
\]
Adding $8(d_0+d_1+d_3)$ and applying the preceding bounds yields
\begin{equation}\label{eq:q}
             8q\le M+P_1(d_1)+P_{03}(d_0,d_3)+8b\le39+8b.
\end{equation}
Together with~\eqref{eq:gates} this forces $b=0$, $q=4$ and $g=h=u=0$. Thus the four arrivals at gates are spent in pairs in exactly two moves to the terminals. Only lane $1$ feeds gate $19$, and this lane feeds no other gate. Consequently $d_1$ is even and $P_1(d_1)\le4$.

We now need $P_{03}\ge14$ for $C$ and $P_{03}\ge15$ for $C'$. Apart from $(d_0,d_3)=(1,1)$, the only options are $(2,0)$ and $(2,1)$ for $C$. Both require equality throughout the first inequality of~\eqref{eq:q}. In particular $K=0$, no weight is wasted or left in $R$, and the transfer bound for lane $0$ is tight. Its budget is negative even with a credit of four, so $I_0=0$. Each of lanes $2,4$ would then have to spend its initial odd weight of seven exactly, with even incoming weight and even expenditures. This is impossible.

It remains that $d_0=d_3=1$. If $d_1=2$, gate $19$ uses two arrivals and no gate can pair the arrivals from lanes $0,3$. Thus $d_1=0$ and $d_2+d_4=2$. The three budgets outside $R$ are now $3,11,3$ before any exchanges. They give
\[
               I\le5+J,\qquad 16+K+2J\le M+I.
\]
Indeed $I_1\le4+J_1$ by evenness. With no exchange between lanes $0,3$ we have $I_0\le1+J_0$ and $I_3\le J_3$ by the same budget calculation. With any exchange, $2(I_0+I_3)\le6+J_0+J_3-4$ suffices. Substituting $J\ge I-5$ into the second inequality gives
\begin{equation}\label{eq:last}
                           K+I\le M-6.
\end{equation}

For $C$, a lane in $R$ supplying two arrivals would need at least $16-7=9$ incoming units, but~\eqref{eq:last} allows only eight. Thus each of lanes $0,2,3,4$ supplies one arrival. The two gates used must give disjoint pairs, one row and one column in Figure~\ref{fig:pair}. Figure~\ref{fig:conflict} shows the shared relay in each of the four cases. Each would have to supply two arrivals, a contradiction.

For $C'$, fix either terminal. The arrivals from lanes $0,3$ must go to different gates, since each has just one gate leading to that terminal and the two gates differ. The partners of lanes $0,3$ must therefore be $2,4$ respectively for $X$, or $4,2$ respectively for $Y$. Lane $2$ starts empty and needs eight units, but~\eqref{eq:last} allows only seven.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,
   guide/.style={draw=Jlight,line width=.5pt},
   val/.style={font=\small,text=Jink},
   badge/.style={rounded corners=2pt,minimum width=9.6mm,minimum height=6.2mm,inner sep=0pt,font=\small,line width=.7pt}]
\node[fhead] at (2.34,1.66) {Moves from the relays};
\node[ftext,anchor=east] at (.39,.45) {Relay};
\node[ftext,anchor=east] at (.39,-.56) {Moves};
\foreach \x/\r/\d in {1/10/1,2.1/11/0,3.2/12/1,4.3/13/1,5.4/14/1}{
 \ifnum\d=0
   \node[site,fill=white,draw=Jlight,text=TPink] at (\x,.45) {$\r$};
   \node[val,text=TPred] at (\x,-.56) {$\mathbf{0}$};
 \else
   \node[site] at (\x,.45) {$\r$};
   \node[val] at (\x,-.56) {$\mathbf{\d}$};
 \fi}
\draw[guide] (-.9,-1.03)--(5.9,-1.03);
\node[ftext] at (2.50,-1.44) {Four moves in total, none to gate $19$};
\draw[guide] (6.54,1.38)--(6.54,-1.52);
\node[fhead] at (9.94,1.66) {Relay needed twice};
\node[ftext,text=TPochre] at (10.91,1.03) {Gate for $Y$};
\foreach \x/\g in {10.20/17,11.62/18}
  \node[badge,draw=TPochre,fill=TPochre!8,text=TPochre] at (\x,.45) {$\g$};
\node[ftext,text=TPteal] at (7.66,-.92) {Gate for $X$};
\foreach \y/\g in {-.45/15,-1.40/16}
  \node[badge,draw=TPteal,fill=TPteal!8,text=TPteal] at (9.04,\y) {$\g$};
\foreach \x/\y/\r in {10.20/-.45/10,11.62/-.45/12,10.20/-1.40/14,11.62/-1.40/13}
  \node[site] at (\x,\y) {$\r$};
\end{tikzpicture}
\caption{Why $47$ pebbles fail for the split. The lane estimates force the counts on the left in any proposed solution from $C$. Each choice of a gate for $X$ and a gate for $Y$ uses one relay twice. For example, gates $15$ and $17$ both need relay $10$, which can send only once.}\label{fig:conflict}
\end{figure}

In particular $\peb_2(G)\ge47$ and $\peb(G,D_*)\ge48$. Both inequalities hold even if the pebbles may travel back and forth between the five levels.

\section{Covering configurations by legal deliveries}\label{sec:cover}

For an upper bound we have to cover \emph{every} configuration of a given size. We give one uniform finite verification for the $22$ single requests and the $\binom{23}{2}=253$ unordered pairs with repetition. The Lean proof establishes the same bounds by a separate argument. We explain below how to reduce the number of pair checks in that argument.

\begin{definition}
A \emph{payment} for $D$ is a configuration $A$ together with moves witnessing that $A$ solves $D$. Its cost is $|A|$. We write $A\le C$ if $A(v)\le C(v)$ for all $v$.
\end{definition}

If $A\le C$, the same moves can be performed while leaving $C-A$ untouched. In particular we may reserve the pebbles delivered by one payment while playing another from the remaining stock. The following finite checks use this observation twice.

\begin{lemma}[Finite upper bounds]\label{lem:cover}
For the graph $G$,
\begin{align*}
 \peb(G,e_v)&\le31 &&\text{for every }v,\\
 \peb(G,e_v+e_w)&\le47 &&\text{if }e_v+e_w\ne D_*,\\
 \peb(G,D_*)&\le48.&
\end{align*}
\end{lemma}

\begin{proof}[Computer-assisted proof]
For each target and proposed upper bound $m$, the certificate lists sufficient subconfigurations. For a single request each entry is a payment for that request. For two requests we allow a payment either for the full target or for one of the two requests at a cost of at most $m-31$. In the latter case the first line of the lemma guarantees the other request from the remaining stock. We check the single requests first.

For each listed entry we start at $A$ and repeatedly play the first remaining move whose source holds at least two pebbles, checking adjacency and updating the two counts. We require that all moves are played and that the resulting configuration meets the indicated requests. This test needs only one legal ordering of the moves.

It remains to show that every $C$ of size at least $m$ contains a listed $A$. We search for an uncovered $C$ in a box $L\le C\le U$, with inequalities taken coordinatewise. Start with $L=0$. Each vertex $i$ has a listed payment supported on $i$ alone. Set $U_i$ one below the smallest size of such a payment. Any configuration outside this box already contains one.

Write $\sigma=|U|-m$. If $\sigma<0$ the box is empty of candidates. Otherwise any candidate has total deficit $|U-C|\le\sigma$, so we may raise each $L_i$ to at least $U_i-\sigma$. An inconsistent interval discards the box. Drop payments $A\nleq U$ from consideration. For every other payment let
\[
  B_A=\{i:A_i>L_i\}.
\]
An empty $B_A$ covers the box. A singleton $B_A=\{i\}$ forces $U_i$ down to $A_i-1$ for any uncovered configuration, after which we repeat the tests. More generally, to avoid $A$ a candidate must have $C_i<A_i$ for some $i\in B_A$. Consequently
\[
        \sum_{i\in B_A}(U_i-C_i)\ge
        \min_{i\in B_A}(U_i-A_i+1).
\]
For pairwise disjoint sets $B_A$ these lower bounds add. If their sum exceeds $\sigma$ the box has no candidate.

Whenever these tests leave a box undecided, select a remaining payment and order its set $B_A$. In the branch indexed by $i\in B_A$, impose $C_i<A_i$ and $C_j\ge A_j$ for every earlier $j\in B_A$. This partitions the configurations avoiding $A$ according to their first deficient coordinate. Each branch strictly decreases $|U|$. If no payment remains in a feasible box, the test fails. Induction on $|U|$ therefore proves the soundness of every successful check, regardless of the choice of payment or ordering.

Table~\ref{tab:checks} gives the complete run of the integer checker in the supplement. No feasible box was left uncovered.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Coverage checks. A box is counted once per recursive call, including the initial call for each target.}\label{tab:checks}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Request & Targets & $m$ & Payments & Boxes\\
\midrule
Single vertex & 22 & 31 & 700,854 & 319,947\\
Two at one vertex & 22 & 47 & 72,868 & 30,253\\
Distinct vertices other than $\{X,Y\}$ & 230 & 47 & 36,095 & 4,810\\
One each at $X,Y$ & 1 & 48 & 2,262 & 1,630\\
\midrule
Total & 275 & & 812,079 & 356,640\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:graph}]
The edge and distance calculations are in Section~\ref{sec:graph}. Apply Proposition~\ref{prop:loss} and Lemma~\ref{lem:cover} to obtain
\[
 \peb(G,2e_X)=\peb(G,2e_Y)=\peb_2(G)=47,
 \qquad \peb(G,D_*)=48.
\]
The right side of~\eqref{eq:strong} for $D_*$ is $47-2+1=46$.
\end{proof}

In particular, $C$ solves \emph{every} two-pebble target other than $D_*$. Adding a pebble anywhere to $C$ suffices for $D_*$. These assertions concern one initial configuration. The uniqueness in Theorem~\ref{thm:profile} concerns the thresholds over all configurations and all demands.

\section{Why the exception disappears at demand three}\label{sec:all}

The cost of stacking on the leaf $1$ determines the slope and the constant term at every demand. To see the constant term we allow one unused pebble at each of fifteen vertices.

\begin{lemma}\label{lem:leaf}
For every $t\ge1$ we have $\peb(G,t e_1)\ge16t+15$.
\end{lemma}

\begin{proof}
Put $16t-1$ pebbles on $3$ and one on each vertex of
\[
  L=\{0,2,4,5,10\}\cup\{12,13,\ldots,21\}.
\]
There are $16t+14$ pebbles in all. Put $\ell_i=1$ on $L$ and $\ell_i=0$ elsewhere. For any position $A$ consider the potential
\[
 \Phi(A)=\sum_i w_i\max\{A(i)-\ell_i,0\},\qquad
 w_3=1,\quad w_8=2,\quad w_6=8,\quad w_1=16,
\]
with all other weights equal to four. For every oriented edge $ij$ we have
\[
                  w_j\le (2-\ell_i)w_i .
\]
Indeed, $3$ has only neighbor $8$, whose other neighbors have weight four. The only neighbor of $1$ is $6$, and the other neighbors of $6$ are $7,9,11$, all outside $L$. These checks cover all edges between unequal weights. A move from $i$ to $j$ loses at least $(2-\ell_i)w_i$ at $i$ and gains at most $w_j$ at $j$. Thus $\Phi$ cannot increase. It starts at $16t-1$, whereas $t$ pebbles at $1$ alone contribute $16t$.
\end{proof}

For the upper bound we need to deliver one requested pebble at a time without spending more than sixteen. Label every initial pebble and pass the union of the labels to the pebble created by a move. Surviving pebbles have disjoint ancestries. Each ancestry is a binary tree whose moves alone suffice for the delivery.

We use the cheap delivery induction of~\cite[Lemma~3.2]{HHH2013} with an estimate for a shortest-path tree, as in the approach of~\cite[Theorem~2.4]{HHH2013}.

\begin{lemma}\label{lem:cheap}
Suppose a tree rooted at $r$ has height at most $d$. For each vertex $v$ let $h(v)$ be the largest distance from $v$ to a descendant, allowing $v$ itself. From more than
\[
                     W_r=\sum_{v\ne r}2^{h(v)}
\]
pebbles on the tree there is a payment for $e_r$ of cost at most $2^d$.
\end{lemma}

\begin{proof}
Process the nonroot vertices in decreasing order of depth, sending every available pair to the parent. Since a parent has height at least one greater than that of its child, the total weight with coefficients $2^{h(v)}$ cannot decrease. If the root remains empty, the final weight is at most $W_r$ since every other vertex retains at most one pebble. This contradicts the initial weight. A pebble at the root has an ancestry of depth at most $d$, so at most $2^d$ initial pebbles suffice.
\end{proof}

For each root in $G$, take the least numbered neighbor one step nearer the root as the parent of each nonroot vertex. The heights can be computed starting at the leaves. In label order we obtain
\[
\begin{array}{c|rrrrrrrrrrr}
 r &0&1&2&3&4&5&6&7&8&9&10\\
 W_r &51&43&56&40&60&34&36&40&33&40&40\\ \hline
 r &11&12&13&14&15&16&17&18&19&20&21\\
 W_r &39&33&40&35&49&42&46&40&55&62&62
\end{array}
\]
For example, the tree rooted at $20$ has $8,5,5,3$ nonroot vertices of heights $0,1,2,3$, respectively. Its sum is $8+10+20+24=62$. Thus $63$ pebbles always permit a payment of cost at most $16$ to any prescribed vertex.

\paragraph{Reducing the pair checks.}
Assume the single-vertex bound of Lemma~\ref{lem:cover} and the double-stack bound of Theorem~\ref{thm:graph}. At a root with $W_r\le46$ a stock of $47$ pays one request and leaves at least $31$ for the other. To include $0,2,4,15$, reroot the trees for $5,7,9,12$, respectively, at the indicated child. Each old tree has height at most three. The new height is at most four, and only the old root and the child change their contributions to the sum. The child had height one, and the old root now contributes at most eight. The resulting bounds are $40,46,46,39$.

Only pairs among $19,X,Y$ remain. For $\{19,r\}$ with $r=X$ or $Y$, keep a pebble already at $r$ if possible and use the single-vertex bound for $19$. Otherwise take disjoint ancestries for two deliveries to $r$. In one of them the last donor is either $19$ or adjacent to $19$. In the first case simply keep a pebble at $19$, and in the second redirect the last move there. The other delivery is unaffected. This leaves only $\{X,Y\}$.

The following observation explains the role of the number $63=47+16$. For a graph $H$ and an integer $m\ge\peb_2(H)$, form a graph $F_m$ on the same vertices by joining distinct $v,w$ precisely when $\peb(H,e_v+e_w)>m$.

\begin{proposition}\label{prop:triangle}
Let $m,b$ be integers with $m\ge\peb_2(H)$ and $b\ge1$. Suppose that $F_m$ is triangle-free and that any configuration on $H$ of size at least $m+b$ permits a payment of cost at most $b$ to any prescribed vertex. Then
\[
                  \peb(H,t)\le m+(t-2)b\qquad(t\ge3).
\]
\end{proposition}

\begin{proof}
Select three requests from the target, with multiplicity. If two coincide, reserve that double stack for the end. Otherwise at least one of the three pairs is missing from $F_m$. Reserve such a pair. In both cases its threshold is at most $m$. Pay the other $t-2$ requests successively, putting the delivered pebbles aside. Before the last such payment at least $m+b$ pebbles are still available, and at least $m$ remain for the reserved pair.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
Lemma~\ref{lem:leaf} gives $\peb_t(G)\ge\peb(G,te_1)\ge16t+15$. The upper bounds for $t=1,2$ follow from Lemma~\ref{lem:cover} and Theorem~\ref{thm:graph}. In particular $F_{47}$ has just the edge $XY$. For $t\ge3$ apply Proposition~\ref{prop:triangle} with $m=47$ and $b=16$ to get
\[
  16t+15\le\peb_t(G)\le\peb(G,t)\le47+16(t-2)=16t+15.
\]
The only possible violation is therefore at size two, where Lemma~\ref{lem:cover} singles out $D_*$ and Proposition~\ref{prop:loss} proves the violation.
\end{proof}

In particular the leaf $1$ attains the maximum stack threshold for every $t$. The pair of terminals is exceptional even though neither terminal is far from the other. The uniqueness statement concerns the ordinary inequality. It does not classify the targets violating~\eqref{eq:strong}.

\section{How small can a counterexample be?}\label{sec:order}

\subsection{A sharp bound for the five paths}

One can prove a size bound for the construction without using pebbling numbers. The relevant feature is that two sources cannot interchange their designated gates while preserving both lengths.

\begin{proposition}\label{prop:paths}
Let $x,y$ be distinct vertices of $H$. For each $i$ in a finite index set, suppose $p_i$ is adjacent to at least one of $x,y$ and there is a walk of length $d_i$ from $s_i$ to $p_i$. Assume that
\begin{enumerate}[label=\textup{(\roman*)},nosep]
 \item both $x,y$ are at distance greater than $d_i$ from $s_i$, and
 \item for $i\ne j$ it is impossible to have both
 $\dist(s_i,p_j)=d_i$ and $\dist(s_j,p_i)=d_j$.
\end{enumerate}
Then $|V(H)|\ge 2+\sum_i(d_i+1)$.
\end{proposition}

\begin{proof}
Every walk from $s_i$ to any $p_j$ has length at least $d_i$, by appending one edge to a terminal. In particular the chosen walks are shortest paths and avoid both terminals. If two paths meet, interchange their suffixes at the meeting point. The resulting two walks have total length $d_i+d_j$. Each is at least as long as its respective lower bound, so both lengths are exact. This contradicts~\textup{(ii)}. The paths are disjoint, proving the count.
\end{proof}

For $G$, take $s_i=i$, $d_i=3$, and $(p_0,p_1,p_2,p_3,p_4)=(15,19,18,16,17)$. A three-step walk to a gate must advance at every step. Thus the off-diagonal relations $\dist(s_i,p_j)=3$ are exactly
\[
                        0\to4\to3\to2\to0.
\]
There are no opposite arrows. Proposition~\ref{prop:paths} gives $2+5\cdot4=22$. In particular, identifying vertices on different paths cannot reduce this example while preserving these distance conditions. This argument bounds graphs with the stated distance pattern. A different construction could avoid the pattern.

\subsection{A restriction on large piles}

The previous argument assumes a particular pattern of paths. There is also a way to force disjoint paths directly from a failed delivery. Let $H$ have diameter $d\ge2$ and let $S$ be a starting configuration. Define
\[
  Z=\{z:\text{no payment for }e_z\text{ contained in }S
                         \text{ has cost at most }2^d\}.
\]
Thus $Z$ depends on $S$, and a vertex may belong to $Z$ even if it is reachable.

\begin{proposition}\label{prop:room}
Suppose $S$ fails to meet a target $T$ of size $t>0$, although $|S|\ge\peb_t(H)$. If $\supp T\subseteq Z$ and $k$ distinct vertices each hold at least $2^{d-1}$ pebbles, then
\[
                       |V(H)|\ge dk+|Z|+2.
\]
\end{proposition}

\begin{proof}
Suppose $|V(H)|\le dk+|Z|+1$. We show that whenever a subconfiguration of $S$ can deliver to some vertex of $Z$, it can deliver to any prescribed $y\in Z$.

Assume the contrary. Within such a subconfiguration take a smallest payment to any member $x$ of $Z$. It cannot pay $y$. Its last move goes from a neighbor $q$ of $x$ to $x$, since $x$ starts empty. We have $q\ne y$ and $q$ is not adjacent to $y$, since a pair at $q$ would otherwise suffice. Also $q\notin Z$, since either of the two disjoint payments producing a pebble at $q$ is smaller.

Call the $k$ vertices in the hypothesis sources. Every source has distance $d$ from every vertex of $Z$. Moreover, no neighbor of a vertex in $Z$ can be within distance $d-1$ of two sources. Those sources could together supply a pair there at a total cost of at most $2^d$.

Take a shortest path from each source to $y$ and omit its last vertex $y$. The resulting paths each contain $d$ vertices outside $Z$. They are disjoint, since after an intersection two sources could reach the same last neighbor of $y$ in $d-1$ steps. None contains $q$, since its distance from each source is at least $d-1$ and it is not adjacent to $y$. By the assumed order bound these paths, $Z$ and $\{q\}$ exhaust the graph.

At most one pebble starts at $q$. Thus at least one of the two payments to $q$ ends with a move $a\to q$. The vertex $a$ lies outside $Z$ by minimality, and cannot be adjacent to $y$. Hence $a$ lies on one of the chosen paths. It is at least $d-2$ steps along that path since $a,q,x$ are consecutive on a walk to $x$, and it cannot be the final neighbor of $y$. It is therefore exactly two steps from $y$. The source of that path can supply a pebble to $q$ at cost at most $2^{d-1}$. If $S(q)=1$, this would pay $x$ at cost at most $2^{d-1}+1$. Hence $S(q)=0$.

Both payments to $q$ now have such a last move. They must come from the same path by the uniqueness of a source within distance $d-1$ of $q$. Therefore both come from the same $a$. The four pebbles assembled at $a$ could instead reach $y$ along the last two edges of the path, a contradiction.

Finally $S$ can put $t$ pebbles on any one vertex of $\supp T$. Separate their ancestries and apply the result just proved to redirect each payment to its assigned request in $T$. This contradicts the assumed failure.
\end{proof}

For example, a failed split satisfying the hypotheses on at most $21$ vertices in diameter four can have at most four piles of size at least eight. If there are four, $|Z|\le3$. The hypothesis on $Z$ is automatic whenever $t\ge2$ and $|S|\ge\peb(H,t-1)+2^d$, since a cheaper first payment would leave enough stock for the other requests.

\subsection{The lower bound for unrestricted graphs}

We give a proof using formal lemmas for the small orders. We describe the main reductions and spell out the numerical test in the diameter-four argument. The full case proofs are in the Lean supplement. In this subsection $H$ is an arbitrary graph, $S_j=\peb_j(H)$ and $A_j=\peb(H,j)$.

\begin{lemma}[Small orders]\label{lem:small}
If $|V(H)|\le10$, then $A_j=S_j$ for every $j\ge1$. If $|V(H)|=11$ and some equality fails, the least failing demand $k$ satisfies $3\le k\le13$ and $\diam(H)=4$.
\end{lemma}

\begin{proof}[Proof using the formal reductions]
The first assertion is \code{Smallest.uptoTen}. Its starting point here is \code{Eight.uptoEight}. At order nine, \code{N9.remaining} leaves diameters three and four, excluded by \code{N9.D3.done} and \code{Diam4.done}. At order ten, \code{DTen.converge} reduces a failure to diameter three with $2\le k\le22$ and $S_k\ge8k+3$. After all but two requests have been paid, just two vertices can be at distance three from both remaining destinations. They carry $10$ or $11$ and $4$ or $5$ pebbles respectively. The lemma \code{PairTen.Duo.medium} rules out this combination together with the separation conditions in the reduction.

For order eleven, \code{Triad.Transfer.restrictXI} reduces a first failure to diameters three and four with $3\le k\le14$, and gives $k\le13$ in diameter four. For diameter three write $L_j=S_j-8j$. The necessary inequalities are $L_k\ge3$ and $L_2\le L_k+6$. Earlier demands satisfy $A_j=S_j$, so the bound on $L_2$ yields $A_j\le8j+L_k+6$ for $2\le j<k$ by the excess estimate \code{Triad.drop}. If $L_k=3$ then $S_k-S_{k-1}\le3$, and \code{TwentyFive.noThree9} excludes this case. For $L_k>3$ the lemmas \code{TwentySix.fast} and \code{TwentySix.slow} exclude respectively $S_k-S_{k-1}\ge4$ and $S_k-S_{k-1}\le3$. The exhaustive split is \code{Triad.Transfer.closeThreeXI}.
\end{proof}

\begin{lemma}[The increase in diameter four]\label{lem:jump}
For every graph on eleven vertices of diameter four and every $k\ge3$,
\[
                         S_k\ge S_{k-1}+8.
\]
\end{lemma}

\begin{proof}[Proof using the formal routing bounds]
Write $r=k-1$ and $L=S_k-16k\ge0$. If the inequality fails, take a vertex $y$ attaining $S_r$ and a configuration $F$ of size $N=S_r-1$ failing to deliver $r$ pebbles to $y$. Then $N\ge16r+8+L$. Adding eight at any one vertex suffices to deliver $k$ to $y$. Adding just two at a vertex other than $y$ cannot suffice. Indeed, if a proposed solution makes no move out of the augmented vertex, neither added pebble contributes to a delivery. Otherwise use the two added pebbles for the first move out of that vertex. Omit this move and each subsequent move that consumes the missing output or its descendant. There is only one line of descent, so at most one delivered pebble is lost. This would give $r$ deliveries from $F$.

Let $c,b,a,f$ count vertices at distances $1,2,3,4$ from $y$, respectively. Let $z$ count distance-four vertices holding at most one pebble. Write $M$ for the mass at distance four and $P$ for the mass at distances at most two. The formal proof gives the estimates
\begin{align}
  F(v)&\le7 &&\text{if }\dist(v,y)=3,\label{eq:third}\\
  M&\le B:=z+(f-z)\big(2(a+z+2\min(b,c))-5\big)_+.\label{eq:fourth}
\end{align}
Here $u_+=\max(u,0)$. The first estimate is \code{FourGame.paymentLimit}. If instead $F(v)\ge8$, eight pebbles at $v$ pay one request, and at least $16r+L$ pebbles remain. These pay the other $r-1$ requests, since $S_1\le28+L$ and $S_j\le16j+12+L$ for $j\ge2$ (\code{ElevenJet.one}, \code{Triad.Transfer.capFour} and \code{Triad.drop}). For~\eqref{eq:fourth}, the proof of \code{D4Weights.noEight} uses the two different effects of adding two and adding eight. It bounds each distance-four pile of size $p\ge2$ by one of two route counts. Either $p+3\le2\min(b,c)$, or $p+5\le2j$ for some $j\le a+z+2\min(b,c)$. Summing gives~\eqref{eq:fourth} by \code{D4SmallArithmetic.fromOutlets}.

Put $W=\sum_v F(v)2^{4-\dist(v,y)}$. A sweep towards $y$ preserves $W$ and leaves at most $r-1$ pebbles at $y$. Thus
\[
   N\le P+7a+M,\qquad 2N+2P\le W+M,\qquad
   W\le16(r-1)+8c+4b+2a+f.
\]
Also $L\ge(f-1)_+$ by the farthest-vertex argument in Lemma~\ref{lem:far} below. For $r=2$ put $N_0=40+(f-1)_+$. The preceding inequalities would require the reverse of
\begin{equation}\label{eq:rows}
  16+8c+4b+2a+f+B < 2N_0+2(N_0-7a-B)_+.
\end{equation}
There are just $340$ rows to check. Take $c+b+a+f=10$, $c\ge1$, $0\le z\le f$, with $a>0$ implying $b>0$ and $f>0$ implying $a>0$. Inequality~\eqref{eq:rows} holds for every row by \code{D4SmallArithmetic.rows_ok}. For each unit increase in $r$ the left bound increases by $16$ and the right bound by at least $32$. This gives the contradiction for every $r\ge2$. The full argument is \code{FourGame.jumpEight}.
\end{proof}
\subsection{The last pair of requests}

\begin{proof}[Proof of Theorem~\ref{thm:order}]
Theorem~\ref{thm:graph} gives $n_2\le22$. The inequality $n_{\mathrm{any}}\le n_2$ follows from the definitions. By Lemma~\ref{lem:small}, to prove the remaining inequality it suffices to rule out a first failure at $3\le k\le13$ on eleven vertices in diameter four.

Write $S_k=16k+L$. Among failing targets of size $k$ at this threshold choose one, $T$, with the fewest occupied sites. Let $C_0$ be a failing starting configuration of size at least $S_k$. Every requested vertex is expensive in a specific sense. No subconfiguration of $C_0$ of size at most eight can deliver a pebble there. Otherwise Lemma~\ref{lem:jump} leaves at least $S_{k-1}=A_{k-1}$ for the remaining requests. In particular every requested vertex is empty and its neighbors hold at most one pebble each.

Choose distinct requested vertices $x,y$. Such a choice is possible since every stack of size $k$ is solvable from $C_0$. Pay every request of $T$ except one at $x$ and one at $y$, spending at most sixteen per request. To see the cost bound, in a shortest-path tree the counts of nonroot vertices at heights $0,1,2,3$ are nonincreasing, since each vertex of positive height has a child of height one less. They sum to ten, so the largest possible sum of the weights in Lemma~\ref{lem:cheap} is $3+6+8+16=33$. At least $48+L$ pebbles are available before the last payment. We are left with a subconfiguration $C\le C_0$ of unused stock satisfying
\[
                    |C|\ge32+L,\qquad C\text{ fails to solve }e_x+e_y.
\]
We retain $C_0,T$ as well as $C$. Nothing here ensures $|C|\ge S_2$, so the result for demand two cannot simply be applied to $C$. The reduction below chooses the pair and the residual configuration together. Only the existence of one such choice is needed.

\Needspace{7\baselineskip}
Call a vertex \emph{remote} if its distances to $x$ and $y$ are both at least three. Call it a \emph{back vertex} if both distances are four. These sets include empty vertices. The formal reduction \code{Triad.Transfer.liveXI} gives a choice of the preceding data with exactly one of the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
 \item There are five remote vertices.
 \item There are four remote vertices, exactly two of which are back vertices. Together the two back vertices hold at least $19$ pebbles of $C$.
\end{enumerate}

We detail how the final formal lemmas close this split.

\smallskip\noindent\emph{Five remote vertices.}
The lemma \code{D4Five.noFive} uses two intermediate vertices $s,t$ from which four pebbles suffice for $x,y$, respectively. It augments $C$ by $16(k-2)$ pebbles at a selected vertex $d$, so that we can demand $k$ pebbles at $x$. The lemma \code{D4Five.slices5} extracts $4k$ payments to $s$. The decomposition in \code{D4Five.group} reorganizes these as four payments for $s$ together with $4(k-1)$ groups of four pebbles. Each group sits on one vertex with two-step routes to both $s$ and $t$. We explain the cancellation in \code{D4Five.unpad}, since some of the four payments for $s$ may themselves use the added stock.

Write $h=4(k-2)$, so that $4h$ pebbles have been added at $d$ and there are $h+4$ groups. If at least $h$ groups are at $d$, delete $h$ of them. The four remaining groups can serve $t$ and the four payments serve $s$. Otherwise let $h-j$ groups be at $d$, where $j>0$. Delete all of these. There are $4+j$ groups away from $d$. Use four for $t$ and up to $j$ for $s$. We need only $(4-j)_+$ of the original payments to $s$, but their combined use of $d$ may exceed the original stock $C(d)$ by as much as $4j$.

Here $C(d)\ge8$ and $d\ne s$. Start with all four payments to $s$ and reduce each to a minimal ancestry tree. While the remaining payments use more at $d$ than $C(d)$ plus the number of deliveries to $d$ retained so far, some payment uses at least three pebbles there. Discarding one that uses at least four saves four immediately. If it uses exactly three, one of these three leaves has a sibling subtree delivering a pebble to $d$ from elsewhere. Indeed, the three leaves cannot all be paired with one another, and a return to $d$ from a leaf at $d$ could be shortened by keeping that leaf. Retain the sibling's delivery for use at $d$ and discard the rest of the payment. This saves three pebbles and supplies a fourth. After $i$ discards, the use of $d$ less the retained deliveries and the original $C(d)$ is at most $4(j-i)$. Thus at most $j$ discards are needed, leaving at least $(4-j)_+$ payments. Hence four pebbles reach each of $s,t$, giving the forbidden split.

\smallskip\noindent\emph{Four remote vertices.}
Write $d,e$ for the back vertices and $u,v$ for the other remote vertices. Move all requests at $y$ to $x$ in $T$. The resulting target has smaller support and can be met from $C_0$. Separate the payments to $x$ according to whether the same initial stock could pay $y$. If enough could change destination we would solve $T$. The proof of \code{ElevenJet.Four.ShiftXI.noAmbi} uses the remaining payments and the eight-pebble restriction to show that $u,v$ cannot both have distance three to both $x,y$.

Suppose, after relabeling, that $v$ is at distance four from $x$. The second vertex of a shortest path from either back vertex to $x$ must be a remote vertex at distance three from $x$. Only $u$ qualifies. Thus both $d,e$ are adjacent to $u$. This is the conclusion of \code{ElevenJet.Four.ShiftXI.commonExit}. Conversely, \code{Triad.Transfer.fourNoCommon} excludes such a common neighbor. Its two cases are that $v$ is also adjacent to both back vertices, settled by \code{Triad.Transfer.D4Grid.Grid.impossible}, or that at least one adjacency is missing, settled by \code{Triad.Transfer.D4One.oneShared}. The latter case uses the lower bound of $19$ on the combined back stock.

The contradictions are assembled in \code{Triad.Transfer.noLive} and \code{Triad.Transfer.safeEleven}. Applying the latter to the order implication in \code{Smallest.intervalFromEleven} gives the claimed bounds.
\end{proof}

\section{A finite test for the remaining orders}\label{sec:cutoff}

The lower bound leaves ten possible orders strictly below $22$. Even for a fixed order the demand in the definition of $n_{\mathrm{any}}$ is unbounded. We bound the stock that a failed stack delivery can leave at a farthest vertex. This gives the diameter-dependent limits in Table~\ref{tab:cutoff}. A general test through demand $3n^2$ for either conjecture appears in~\cite[Theorem~18]{AppozaiLarge}. Our table concerns the ordinary inequality alone. Its first row records the bound furnished by the same calculation at diameter two. We will be able to omit that row altogether.

\begin{theorem}\label{thm:finite}
Let $H$ have order $n$ between $12$ and $21$ and diameter $d\ge2$. Let $K$ be the corresponding entry of Table~\ref{tab:cutoff}. If $\peb(H,j)=\peb_j(H)$ for $2\le j\le K$, then equality holds for all positive $j$.
\end{theorem}

\begin{table}[htbp]
\centering\small
\caption{Sufficient upper limits on the demand to be tested. The entries are bounds on a test, with no assertion that the tests have been completed.}\label{tab:cutoff}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Order $n$ &12&13&14&15&16&17&18&19&20&21\\
\midrule
$d=2$ &36&45&55&65&77&90&104&118&134&151\\
$d=3$ &32&38&45&52&61&70&80&90&102&114\\
$d\ge4$ &33&39&45&52&60&68&76&85&95&105\\
\bottomrule
\end{tabular}
\end{table}

For the next two lemmas let $H$ be any graph of order $n$ and diameter $d\ge2$. Put $R=2^d$ and $S_j=\peb_j(H)$. Fix a root $r$, write $\ell(v)=\dist(v,r)$ and give $v$ weight $w(v)=2^{d-\ell(v)}$. Let $f$ be the number of vertices at distance $d$, and $m=n-1-f$. Write $a_+=\max(a,0)$ and $W(C)=\sum_v C(v)w(v)$.

For $f>0$ the first bound below is the farthest-layer estimate of Davis~\cite[\S1]{DavisFar}. It also follows from Appozai's bound for two sets at distance at least $d$~\cite[Theorem~12]{CrossingFamily}, taking the farthest layer and $\{r\}$.

\begin{lemma}\label{lem:far}
For $k\ge1$ we have $S_k\ge kR+(f-1)_+$. If $C$ fails to put $k$ pebbles at $r$, then
\begin{equation}\label{eq:basicW}
  W(C)\le(k-1)R+mR/2+f.
\end{equation}
\end{lemma}

\begin{proof}
A pile of size $kR-1$ at one end of a diameter cannot put $k$ pebbles at the other, by the distance weights. If $f>0$, put this pile on one farthest vertex $s$ for the given root, and add a single pebble on each other farthest vertex. Give the added pebbles weight zero until used, and give newly produced pebbles at those sites weight two. All other pebbles keep their prescribed weights. Two zero-weight pebbles cannot meet, and the partner of a zero-weight pebble has weight two. Any neighbor of such a site has weight at most two. Hence no move increases weight, proving the claim. For~\eqref{eq:basicW} sweep pairs towards the root on shortest paths. This preserves $W$ and leaves at most one pebble on each nonroot vertex and at most $k-1$ on the root.
\end{proof}

We use the elementary fact that nonnegative integral move counts suffice if the final balances meet the target. Here a balance is initial stock plus arrivals less twice the departures. Cancel directed cycles of positive counts, subtracting one on each arc of the cycle. This can only improve balances. The remaining counts can be played in a topological ordering of their sources.

For the move-table formulation, sparsity and removal of pebbles from a prescribed source, see~\cite[Lemmas~8--10]{AppozaiLinear}. In the next lemma we count only the arcs crossing a cut on shortest paths from the specified source to the root.

\begin{lemma}\label{lem:cone}
Suppose $C$ fails to put $k$ pebbles at $r$, but $C+R e_s$ can put $k+1$ there for a vertex $s$ with $\ell(s)=d$. Then
\[
                  C(s)\le mR+2(f-R/2-3)_+.
\]
\end{lemma}

\begin{proof}
Let $U$ consist of the internal vertices on shortest $s,r$ paths and put $a=|U|\ge1$. We may assume $C(s)\ge aR$, since $a\le m$. We first improve~\eqref{eq:basicW} to
\begin{equation}\label{eq:absorb}
              W(C)\le kR-1+(m-a)R/2+f-1.
\end{equation}
Sweep pairs toward $r$ from every vertex except $s$ and $r$. Each occupied $v\in U$ now has one pebble. Use $(2^{\ell(v)}-1)w(v)=R-w(v)$ pebbles from $s$ to complete a delivery through $v$. These payments cost at most $aR$ in all and preserve weight. Send any further full groups of $R$ from $s$ to $r$. The stock remaining on $s,r$ has weight at most $kR-1$, and the vertices of $U$ are empty. This gives~\eqref{eq:absorb}.

Now choose integral move counts $q_{ij}$ solving the augmented problem with as few positive entries as possible. On any directed cut from $A$ to its complement, the positive arcs crossing in this direction form a forest when viewed as undirected edges. Indeed a cycle in this bipartite graph has even length. Alternately adding and subtracting the minimum count on the subtracting edges preserves all balances and reduces the number of positive entries.

Call an arc $i\to j$ usable if $\ell(j)=\ell(i)-1$ and $q_{ij}\ge2^{\ell(j)}$. Let $A$ consist of vertices reachable from $s$ by usable arcs, including $s$. We have $r\notin A$. Otherwise subtract $2^{\ell(j)}$ moves on each arc entering $j$ along such a path. This removes the need for the added $R$ pebbles and lowers the delivery by one, contradicting the failure of $C$.

Double $w$ outside $A$ and keep it unchanged on $A$. Only a move from $A$ to its complement that decreases distance can increase this new weight. On each such positive arc the total gain is at most
\[
               (2^{\ell(j)}-1)w(j)=R-w(j)\le R-2.
\]
In fact $j\ne r$, since a single move into $r$ would make that arc usable. The two endpoints belong to $\{s\}\cup U$, by extending the distance-decreasing path through $j$ to $r$. The forest property bounds the number of these arcs by $a$. Comparing initial and final weights thus gives
\[
             2(k+1)R\le 2W(C)-C(s)+R+a(R-2).
\]
Using~\eqref{eq:absorb} yields $C(s)\le mR+2f-4-R-2a$. Since $a\ge1$, the stated estimate follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
We claim $S_{k+1}\ge S_k+R$ for every $k\ge K$. Otherwise choose $r$ attaining $S_k$ and a failing $C$ of size $S_k-1$. Since $S_{k+1}\le S_k+R-1=|C|+R$, adding $R$ pebbles anywhere now suffices for $k+1$ at $r$. By Lemmas~\ref{lem:far} and~\ref{lem:cone}, and the fact that nonfar vertices have weight at least two,
\[
  2\big(kR+(f-1)_+-1\big)
    \le 2|C|\le W(C)+\sum_{\ell(s)=d}C(s)
    \le (k-1)R+mR/2+f+f\big(mR+2(f-R/2-3)_+\big).
\]
Rearrangement gives
\begin{equation}\label{eq:test}
   2(k+1)R+4(f-1)_+
     \le (2f+1)mR+4f(f-R/2-3)_++2f+4.
\end{equation}
For each column and row of Table~\ref{tab:cutoff}, substitute $k=K$, $m=n-1-f$ and $0\le f<n$. Taking $R=4,8,16$ respectively gives strict reversals in all $495$ tests. For the last row $2(K+1)>(2f+1)m$ in every case, so increasing $R$ preserves the strict reversal. Increasing $k$ also preserves it. This proves the claim.

Finally, $K\ge n$. In a configuration of size $S_{k+1}\ge(k+1)R$ some vertex has at least $R$ pebbles. These can pay any one request along a shortest path, leaving at least $S_k$ for the others. Induction proves the theorem.
\end{proof}

For completeness, in a complete graph on $n\ge2$ vertices, $2t+n-2$ pebbles suffice for any target of size $t$. Reserve all requests already met. If $j>0$ requests remain, the unreserved stock has size $t+j+n-2$ and at least one vertex is empty. There are at least $\ceil{(t+j-1)/2}\ge j$ available pairs. Conversely a pile of $2t-1$ and $n-2$ other singletons cannot pay $t$ at the empty vertex, since the number of pebbles at the target plus the number of disjoint pairs elsewhere is initially $t-1$ and cannot increase.

\begin{corollary}\label{cor:minimum}
Both ordinary minima $n_{\mathrm{any}}$ and $n_2$ equal $22$ if and only if all the ordinary inequalities in Table~\ref{tab:cutoff} hold on the indicated orders and diameters. To settle $n_2$ alone it suffices to test demand two.
\end{corollary}

\begin{proof}
If both ordinary minima are $22$, every smaller graph passes the indicated tests. Conversely, if they all pass, Theorem~\ref{thm:finite} and the complete graph case exclude every order from $12$ through $21$. Theorem~\ref{thm:order} gives the conclusion. The assertion for $n_2$ follows directly from its definition and the same order bounds.
\end{proof}

\subsection{Eliminating the diameter-two row}\label{sec:two}

For a noncomplete graph $H$ its vertex connectivity $\kappa$ is the minimum of $|N[Z]\setminus Z|$ over nonempty vertex sets $Z$ with $N[Z]\ne V(H)$. Here $N[Z]$ is the union of the closed neighborhoods of the vertices of $Z$. The demand-two case of the ordinary inequality appears in~\cite[Theorem~1]{AppozaiF}.

\begin{theorem}[Diameter at most two]\label{thm:two}
Let $H$ have order $n$. If $\diam H\le2$, then $\peb(H,t)=\peb_t(H)$ for every $t\ge1$. At diameter exactly two the stack price satisfies
\[
  \max\{n+2t-2,n+4t-2-\kappa\}\le\peb_t(H)
  \le\max\{n+2t-2,n+4t-1-\kappa\}.
\]
\end{theorem}

\begin{proof}[Proof outline and formal verification]
Write $S_t=\peb_t(H)$ and $P(C)=\sum_v\floor{C(v)/2}$. The one-vertex case is immediate, and complete graphs of order $n\ge2$ were settled before Corollary~\ref{cor:minimum}.

Suppose now that the diameter is two. The lower bound holds on every connected noncomplete graph. For the cut argument and the bound see~\cite[Lemma~6 and Theorem~8(1)]{AppozaiLarge}. The lower bound is attained for graphs with a universal vertex~\cite[Theorem~3]{AGH} and more generally when, for each $v$, any two vertices outside $N[v]$, allowing repetition, have a common neighbor with $v$ (see~\cite{CommonRoutes} and~\cite[Theorem~8(2)]{AppozaiLarge}).

For the first bound leave the root empty, put $2t-1$ pebbles at a second vertex and one at each remaining vertex. There are only $t-1$ pairs, and every delivery to the root consumes at least one pair. For the second bound put $4t-1$ pebbles at a vertex of a minimizing set $Z$ and one at each other vertex except the boundary and the chosen root outside $N[Z]$. There are $n+4t-3-\kappa$ pebbles. Count disjoint pairs separately at each vertex of $Z$, individual pebbles on the boundary and twice the number of disjoint pairs outside $N[Z]$, replacing the root's contribution by twice its stock. This score starts at $2t-1$ and cannot increase. In particular no edge joins $Z$ directly to the exterior of $N[Z]$.

\smallskip\noindent\emph{Cuts of size at most two.}
We extend two bounds for stacks~\cite[Theorem~2.7 and Corollary~2.13]{HHH2013} to arbitrary targets. Every target of size $t$ can be paid with $n+4t-3$ pebbles, or with $n+4t-4$ if $S_1\le n$ (\code{Lundberg.serve_all} and \code{Lundberg.serve_all_of_class_zero}). The proofs induct on the demand by removing a payment costing at most four whenever one exists. The remaining case, with no such payment, is handled by \code{Lundberg.NoCheap.serve}.

When $\kappa\le2$, the cut bound gives $S_t\ge n+4t-4$. If $S_1>n$, let $F$ be a stock of size $n$ that cannot reach a vertex $x$. Each vertex carrying a pair must be two steps from $x$. Choose an intermediate neighbor for each such vertex. An occupied neighbor or a neighbor shared by two choices would allow a delivery to $x$. Hence the chosen neighbors are empty and distinct. Counting these empty vertices and $x$ shows that some $a$ has $F(a)\ge3$. Add $(t-1)(F(a)+1)$ pebbles at $a$. Of any $t$ disjoint delivery trees for $x$, one would use at most $F(a)$ leaves at $a$ and would therefore work in $F$. Thus $S_t\ge n+4t-3$. In either case $S_t$ suffices for every target. The universal bound $n+4t-3$ also implies the asserted upper estimate when $\kappa\le2$.

\smallskip\noindent\emph{Larger cuts.}
For $\kappa\ge3$ we use the following consequence of the delivery lemma \code{Lundberg.Near.closedC}. Suppose every requested site is empty and
\[
             P(C)\ge t,\qquad |C|\ge n+4t-2-\kappa .
\]
Then $C$ pays the target if at least two distinct sites are requested or if the second inequality is strict. The lemma requires that each vertex with a pair lie within two steps of every request, as it does here. Its proof uses paths of single pebbles along which a pair can advance. When fewer than $2t$ pairs remain, a cut argument supplies the required paths. With at least $2t$ pairs the proof counts boundary vertices of components left after matching piles of three. The equality case uses the second requested site to reroute a delivery.

To apply the lemma at $S_t$, reserve any pebble already at a requested site and induct on $t$, using $S_{t-1}+1\le S_t$ for $t\ge2$. Indeed, take a root attaining $S_{t-1}$ and a stock of size $S_{t-1}-1$ failing there at demand $t-1$. Adding one pebble at the root cannot suffice for $t$ deliveries, since at most one delivery tree uses the added pebble. A single requested site is covered by the definition of $S_t$. Otherwise at least two sites are empty, so $|C|\le 2P(C)+n-2$. The lower estimates now give both inequalities above.

For the upper estimate start with $\max\{n+2t-2,n+4t-1-\kappa\}$ pebbles and a single root. Again reserve any pebble at the root and induct. For an empty root, $|C|\le2P(C)+n-1$ gives $P(C)\ge t$ by integrality, and the stock inequality is strict. This proves the upper estimate. The supplement gives the full proofs in \code{Lundberg.Near.closedA} and \code{Lundberg.Near.exact_to_one}. The theorem \code{CompareTwo.ordinary} translates the delivery result to our conventions.
\end{proof}

\begin{corollary}\label{cor:114}
To decide whether both ordinary minima are $22$, it suffices to check graphs on $12$ through $21$ vertices of diameter at least three. In this test the demand need never exceed $114$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:two} removes every diameter at most two from Corollary~\ref{cor:minimum}. The largest entries left in Table~\ref{tab:cutoff} are $114$ for diameter three and $105$ for larger diameters.
\end{proof}

\section{Strong bounds and exceptional targets}

The graph of Theorem~\ref{thm:graph} has a ratio of $48/47$ between the hardest target of size two and the hardest double stack. We turn to the minimum-order and minimum-diameter questions posed in~\cite{Lundberg2026}, and to what the strong inequality tells us about individual pairs.

\subsection{Smallest witnesses}

Theorems~\ref{thm:order} and~\ref{thm:strong-orders} put all three minimum orders between $12$ and $22$. Each minimum diameter is either three or four. Indeed, Theorem~\ref{thm:two} rules out diameter at most two for ordinary failure at every demand, and Proposition~\ref{prop:ten-diameter} below does so for strong failure at demand two. The graph of Theorem~\ref{thm:graph} realizes all three failures in diameter four. It remains open whether a single graph attains all three minimum orders.

\needspace{14\baselineskip}
A split that merely ties the hardest double stack violates~\eqref{eq:strong}. Theorem~\ref{thm:strong-orders} rules out even a tie through order eleven. An earlier computational search by Nahata~\cite{Nahata2026} was incomplete at orders seven through nine. The following argument works with a single configuration of arbitrary size.

\begin{proposition}\label{prop:strong-small}
Let $H$ have at most eight vertices and let $x\ne y$. If a configuration $C$ solves $2e_x$ and $2e_y$ separately, then it solves $e_x+e_y$. Consequently
\[
             \peb(H,e_x+e_y)+1\le\peb_2(H).
\]
In particular, at demand two a violation of the strong inequality needs at least nine vertices.
\end{proposition}

The improvement to twelve uses the size of the configuration.

\begin{proof}
Suppose that $C$ pays both doubles but fails the split. Trace the two pebbles of a double delivery back through the moves that produced them. We obtain two trees using disjoint initial pebbles. Either tree can be played by itself. We must have $C(x)=C(y)=0$, since we could reserve an initial pebble at either terminal and keep one of the opposite trees intact.

\smallskip\noindent\emph{Where the trees can meet.}
With brackets denoting closed neighborhoods, put
\[
 A=N(x)\setminus N[y],\quad B=N(y)\setminus N[x],\quad
 U=V(H)\setminus(N[x]\cup N[y]).
\]
Call $A,B$ the gates of $x,y$, respectively. In either tree for $x$, a move from a neighbor of $y$ could be diverted to $y$ while keeping the other tree for $x$. A pebble reaching $y$ would also suffice. Moreover, as soon as a tree makes a move from a neighbor of $x$, we can send that pebble to $x$ and stop. Thus we may take each tree to use only moves within $U$, followed on each branch by entry into a gate in $A$ and then delivery to $x$, allowing initial stock at the gate. The symmetric statement holds for $y$. Both gate sets are nonempty.

Use the two trees for $y$ to divide the stock on $U$ into two parts. In the move sequence consume initial pebbles before arrivals at each site, then trace the trees. At each site at most one move consumes a single initial pebble together with an arrival. Thus at most one tree uses an odd number of initial pebbles there. Distribute unused pebbles in pairs, giving any last singleton to the odd part if there is one. Writing $c'=\lfloor c/2\rfloor$ and restricting all three configurations to $U$, we obtain
\begin{equation}\label{eq:residues}
          C_1+C_2=C,\qquad C_1'+C_2'=C'.
\end{equation}
Each part, with the original stock on $B$, pays $y$. Hence neither part, even with all of $A$, pays $x$. We can also exchange the roles of the terminals, using a new partition.

Each gate holds at most one pebble. If it touches a site in $U$ holding a pair, it is empty, since one part retains a pair there. A site touching a gate holds at most five pebbles, since three pairs would put two pairs in one part.

\smallskip\noindent\emph{At most two sites in $U$.}
With at most one site, choose a tree for each terminal using at most half the stock there. These payments fit together. With two sites, if one holds at most one pebble, match the two trees for $x$ with the two for $y$ so that no matched pair overuses that site. At the second site the two matches together use at most twice its stock, so one match fits.

Thus both sites hold pairs and every gate they touch is empty. The two trees for $x$ therefore require four arrivals from $U$. Moves within $U$ cannot increase the number of pairs there, so each site holds at least two pairs if both touch gates. To see that both do, take the sources of the two arrivals at the last gate of one $x$-tree. They cannot both touch any one $y$-gate, since we could redirect both arrivals and keep the other $x$-tree. Some site of $U$ touches a $y$-gate, since no gate holds a pair. It follows that we can choose distinct sites touching gates of the respective terminals. Each has four pebbles available, giving the split.

\smallskip\noindent\emph{Collecting pairs.}
We record the loss when the two parts in~\eqref{eq:residues} are played separately. Choose a list of sites of $U$. At each in turn send all available pairs to one chosen later site or to a gate $a$ of $x$, using the same choices in both trials. For initial stock $c$ and a lower bound $z$ on total arrivals in the two trials, the total number sent is at least
\[
     L(c,z)=\max\{c',\lfloor(c+z-1)/2\rfloor\}.
\]
Indeed the initial pairs are preserved, and addition of the two rounded halves loses at most one unit. In particular
\begin{equation}\label{eq:sweep-nine}
 c+z\le 2L(c,z)+1+\mathbf{1}_{z>0}.
\end{equation}
If $\alpha=C(a)$, at most $2-2\alpha$ pebbles in total may arrive at $a$, or one trial pays $x$. We use letters for sites also for their stocks. Collecting from $v$ through $p$ to $a$ gives $p+v'+4\alpha\le6$. If $r$ is another neighbor of $a$ in $U$, distinct from $p,v$, sending also from $r$ to $a$ gives
\begin{equation}\label{eq:two-contacts}
                      p+r+v'+4\alpha\le7 .
\end{equation}

\smallskip\noindent\emph{A single gate.}
There remain three or four sites in $U$. On at most eight vertices one side, say $x$, has a single gate $a$. Let $P$ be its neighbors in $U$. The two trees for $x$ need four pebbles at $a$ in total, so $P\ne\varnothing$ and
\begin{equation}\label{eq:need-nine}
             8\le 2\alpha+\sum_{p\in P}p+\sum_{v\in U\setminus P}v'.
\end{equation}
Indeed give weight four to each pebble at $x$, two at $a$, one at each site of $P$ and one per pair elsewhere in $U$. No move of the restricted delivery increases this sum.

Suppose $P=\{p\}$. In the component of $p$ within $U$, let $D,F,J$ be the layers at distances one, two and three from $p$. There are at most three sites besides $p$. Giving weights $16,8,4,2,1$ at $x,a,p,D,F$ and one per pair in $J$ yields
\[
     32\le 8\alpha+4p+2C(D)+C(F)+\sum_{v\in J}v',
\]
where $C(D)$ denotes total stock. Collect from the outside in, choosing one parent per site. Use $L$ successively to count guaranteed arrivals, say $Q$ at $p$. The last step into $a$ gives $p+Q+4\alpha\le6$. At the sites in $J$ the count of pairs is exact. By~\eqref{eq:sweep-nine} the loss in layers $D,F$ is at most
\[
  2\bigl(|D|+\min\{|D|,|F|\}\bigr)+|F|+\min\{|F|,|J|\}\le7,
\]
since each donor uses one parent and $|D|+|F|+|J|\le3$. Hence $32\le8\alpha+4(p+Q)+7\le31$, impossible.

If $|U|=3$ and all three sites touch $a$, direct collection gives $\sum_{p\in P}p\le 2(2-2\alpha)+3$, contradicting~\eqref{eq:need-nine}. If just $p,r$ touch $a$, the third site $v$ either touches one of them, when~\eqref{eq:two-contacts} contradicts~\eqref{eq:need-nine}, or can be omitted from the potential, with the same contradiction by direct collection.

\smallskip\noindent\emph{Four sites in $U$.}
Now $B=\{b\}$. Among the neighbors of $a$ in $U$ there is at most one pair in total. Indeed the double delivery to $y$ supplies four disjoint trees ending at $b$, including any pebble already there. Removing a pair at a site of $U$ costs at most one tree. If the pebbles occur in different trees, replace the missing leaf in one tree by the subtree producing the sibling of the missing leaf in the other. The sibling is produced at the same site. Thus two removed pairs would still leave two trees for $b$, while the pairs themselves would pay $x$ through $a$. The same bound holds at $b$.

Choose $p$ touching $a$ but not $b$, and $q$ touching $b$ but not $a$. Indeed one of the two trees for $x$ uses no initial pebble at $a$, so if all its last donors touched $b$ we could redirect both arrivals there. The same argument applies to $y$. Choose a second neighbor $r$ of $a$ in $U$ and call the remaining site $v$. Since a gate next to a pair is empty, the pair bound gives
\[
           2\alpha+p+r\le4,\qquad q\le3.
\]
If $v$ also touched $a$, we would have $2\alpha+p+r+v\le5$, inconsistent with~\eqref{eq:need-nine}. Thus
\[
             8\le2\alpha+p+r+q'+v',\qquad v'\ge3.
\]
Consequently $v$ cannot touch $b$ either, so $r$ touches $b$.

The site $v$ must touch $p$ or $r$. Otherwise it is isolated within $U$, when we omit it from~\eqref{eq:need-nine}, or it touches only $q$ there. In the latter case the weights $8,4,2,2,1$ at $x,a,p,r,q$ and one per pair at $v$ give
\[
                16\le4\alpha+2(p+r)+q+v'\le8+6
\]
by collection through $q$ to $b$. Thus~\eqref{eq:two-contacts} applies, forcing $q'\ge1$. Interchanging sides gives $p'\ge1$ and shows that $v$ touches $q$ or $r$. Hence both gates are empty, $p,q\in\{2,3\}$, $r\le1$ and $r+v'\ge4$.

If $v$ touches $r$, send $v'$ pebbles there. Send one pebble from $r$ to each gate and one each from $p,q$ to their respective gates. Otherwise $v$ touches both $p,q$ and $v'\ge(4-p)+(4-q)$. Indeed this is immediate for $v'\ge4$, and $v'=3$ forces $p=q=3$ by the two potential bounds. Raise both stocks to four. Either way we obtain the split, proving the pointwise assertion.

\smallskip\noindent\emph{From configurations to thresholds.}
If a configuration $C$ of size $\peb_2(H)-1$ fails the split, pay $2e_y$ from $C+e_x$. If the added pebble is used, its first move requires a second pebble at $x$ made from $C$. Keep that pebble and the other tree for $y$, a contradiction. Thus $C$ pays $2e_y$ and similarly $2e_x$. The pointwise assertion rules this out, proving the discount. A stack already satisfies~\eqref{eq:strong}. The formal statements are \code{Nine.pointwise}, \code{Nine.discount} and \code{Nine.lower}.
\end{proof}

\begin{remark}
The pointwise assertion is close to sharp. The ten-vertex example of Modi~\cite[p.~6, items 3--4]{Modi} is the case $m=2$ of Appozai's crossing family~\cite[Theorem~2]{CrossingFamily}. Take four sites in a $2$ by $2$ array, a gate for each row and column, and terminals $x,y$. Join each site to its two gates, the row gates to $x$ and the column gates to $y$, with no further edges. Put two pebbles at each site. Rows pay $2e_x$, and columns pay $2e_y$. Give weights $1,2,4$ to sites, gates and terminals. The split needs the entire initial weight of eight, so every move must go forward. It would take both sites of a row and both sites of a column, which overlap. Thus the least order for failure of the pointwise assertion is nine or ten. This example concerns a fixed stock of eight pebbles. The terminals are four steps apart, so the double-stack threshold is at least $32$. The formal statements are \code{TenArray.example10} and \code{TenArray.fourSteps}. To identify the crossing graph, take the two diagonals of the array as the two classes of sources. The rows and columns are the two perfect matchings between these classes.
\end{remark}

\subsection{Which pairs can be exceptional?}

The argument of Proposition~\ref{prop:strong-small} counts the vertices available to the delivery trees. This gives a test for a specified pair even when the graph is large.

\begin{corollary}\label{cor:sparse}
Let $x\ne y$ and suppose $\peb(H,e_x+e_y)\ge\peb_2(H)$. Then
\[
           |V(H)|\ge 9+|N(x)\cap N(y)|.
\]
Moreover $x,y$ have at least three common nonneighbors outside $\{x,y\}$, and each has at least five nonneighbors other than itself. In particular every vertex of degree at least $|V(H)|-5$ is isolated in $F_m$ for $m\ge\peb_2(H)$.
\end{corollary}
\begin{proof}
A failing configuration of size $\peb_2(H)-1$ pays both doubles by the last argument of Proposition~\ref{prop:strong-small}. A common neighbor belongs to neither gate set and cannot be used in either restricted double delivery. If at most eight vertices lie outside the common neighborhood, then $2+|U|+|A|+|B|\le8$. This is the only order bound used in the pointwise proof, giving a contradiction. The exclusion of $|U|\le2$ used no bound on the order. For $|U|=3$ the single-gate argument excludes either side having only one gate. Thus $|B|+|U|\ge5$ in every case, and these vertices all miss $x$. Interchange $x$ and $y$ for the other bound. The formal statements are \code{Nine.restrictions}, \code{Nine.endpoints} and \code{Nine.isolated}.
\end{proof}

\begin{proposition}\label{prop:contacts}
Let $x\ne y$ and suppose $\peb(H,e_x+e_y)\ge\peb_2(H)$. Put
\[
  U=V(H)\setminus(N[x]\cup N[y]),\quad
  W=(N(x)\cup N(y))\setminus\{x,y\},\quad
  d_i=|N(i)\cap W|\quad(i\in U).
\]
Then $H$ has four vertices inducing exactly one edge, and
\[
                        \sum_{i\in U}(4-d_i)_+\ge3.
\]
If every $d_i\ge3$, there are at least three distinct sites $i\in U$ with $d_i=3$ whose neighbors in $W$ all belong to the same side, either $A$ for all three sites or $B$ for all three. Here $A=N(x)\setminus N[y]$ and $B=N(y)\setminus N[x]$.
\end{proposition}

\begin{proof}[Proof from the delivery trees]
Take a failing stock of size $\peb_2(H)-1$. Both doubles are possible. Use the private gates $A,B$ of Proposition~\ref{prop:strong-small}. The set $W$ includes the common neighbors as well. Write $q_i=\floor{C(i)/2}$ and $P=\sum_i q_i$. All pairs lie in $U$. Each vertex of $W$ adjacent to a pair is empty and sees at most two pairs, counting multiplicity. Indeed, divide the stock as in~\eqref{eq:residues} using the opposite double. A singleton and one incident pair, or three incident pairs, would give one part a delivery to the other terminal. The pair bound \code{PairFloor.four} gives $P\ge4$.

Suppose every private gate misses at most one vertex of $U$. Each misses at least two pairs, so its unique missed vertex carries at least four pebbles. Choose a private gate $a$ holding a pebble if possible, and exchange $x,y$ if necessary so that $a\in A$. In a restricted delivery to $y$ through $b\in B$, some input from $i\in U$ must come from a site missing $a$. Otherwise redirect one arrival to $a$ if $a$ is occupied, or both arrivals if all private gates are empty. This would leave the other delivery to $y$ intact. Thus $i$ is the unique vertex missed by $a$. The unique vertex $j$ missed by $b$ differs from $i$ and touches $a$. Four pebbles at each of $i,j$ now give the split through $b,a$.

Consequently some $a\in A$, up to exchanging sides, misses distinct $i,j\in U$. If $xy$ is absent, $\{x,a,i,y\}$ induces just $xa$. If $xy$ is present, use $\{x,y,i,j\}$ when $ij$ is absent and $\{i,j,a,y\}$ otherwise (\code{ComplementBooks.strongPattern} and \code{ComplementBooks.coDiamondPrice}).

Let $e$ count the empty vertices of $W$ and put $n=|V(H)|$. The stock constructed in the proof of Proposition~\ref{prop:ten-diameter} shows that $n+2\le\peb_2(H)$, whatever the diameter of $H$ (\code{Ten.start}). Since $|C|=\peb_2(H)-1$ and both terminals are empty,
\[
 n+1\le |C|\le 2P+n-2-e,\qquad
 \sum_{i\in U}d_iq_i\le 2e\le4P-6.
\]
A zero $d_i$ suffices for the stated sum. Otherwise every $q_i\le2$, so $6\le\sum_{i\in U}(4-d_i)q_i\le2\sum_{i\in U}(4-d_i)_+$ (\code{GateLoad.scarcity}).

Finally suppose $d_i\ge3$ throughout. Then $3P\le4P-6$, so $P\ge6$. If each terminal has a neighbor seeing two pairs, the two supplies overlap, since disjoint ones pay the split. Set aside their union of at most three pairs. No vertex of $W$ sees two remaining pairs, since the opposite supply is still available. The chosen neighbor of $x$ was empty and saw exactly its two reserved pairs, so it sees none. Hence $3(P-3)\le e-1\le2P-4$, forcing $P\le5$ in contradiction to $P\ge6$. Say no neighbor of $x$ sees two pairs. Count each incidence at a neighbor of $x$ twice. The total is still at most $2e$. Each pair contributes at least four except at sites with exactly three neighbors in $W$, all in $B$. Each such site accounts for a deficit of at most two, so we need at least three of them (\code{GateLoad.orientation}). The last two assertions, in terms of prices, are \code{GateLoad.strongCost} and \code{GateLoad.strongTriple}.
\end{proof}

On the $22$-vertex graph, the terminals have a common neighbor, vertex $19$. On smaller graphs the neighborhood restrictions alone leave several possibilities. To exclude them we must also use the size of the stock.

\subsection{The strong inequality in diameter two}

\begin{proposition}\label{prop:ten-diameter}
If $\diam H\le2$, then every pair of distinct vertices $x,y$ satisfies
\[
                 \peb(H,e_x+e_y)+1\le\peb_2(H).
\]
There is no restriction on the order of $H$.
\end{proposition}
\begin{proof}[Proof from the formal diameter-two estimate]
Put $n=|V(H)|$ and $t=|D|$. The estimate \code{floor_six} in the namespace \code{Lundberg.SplitStreets} gives
\[
  n+4t\le\peb_t(H)+6
   \quad\Longrightarrow\quad
  \peb(H,D)+s(D)\le\peb_t(H)+1 .
\]
Here $s(D)$ counts the vertices with positive demand. The key case bound is \code{price_six}. If the conclusion fails, then
$\peb(H,D)+s(D)+5\le n+4t$.
The formal proof reduces a failure to a residual stock after paying the requests that can be served cheaply. It allows previous payments to be reassigned, provided the displaced requests are restored. The displayed implication follows at once by comparing the two bounds.

For $t=2$ and $x\ne y$ we have $n\ge2$ and need only $\peb_2(H)\ge n+2$. To see this, leave a prescribed root empty, put one pebble on every other vertex and add two pebbles at a single occupied vertex. These $n+1$ pebbles contain only one pair. A move can pass this pair along a chain of singletons, but once a pebble reaches the empty root no pair remains. Thus a double stack at the root is impossible. Apply the estimate to $D=e_x+e_y$, for which $s(D)=2$. This is \code{small_everywhere}.
\end{proof}

There is also a conclusion for higher demands. In diameter at most two, the strong inequality holds for every positive demand if $H$ is complete or if deleting at most five vertices disconnects it. The proof for a cut is \code{strong_cut_le_five}. The theorem \code{five_moves} covers both cases directly in terms of legal moves. No such restriction on a cut is needed in Proposition~\ref{prop:ten-diameter}.

\subsection{The strong inequality through order eleven}

\begin{theorem}\label{thm:strong-orders}
If $|V(H)|\le11$ and $x,y$ are distinct vertices of $H$, then
\[
             \peb(H,e_x+e_y)+1\le\peb_2(H).
\]
Thus~\eqref{eq:strong} holds for every target of size two on these graphs, and
\[
             12\le n_2^{\mathrm{s}}\le n_2\le22.
\]
\end{theorem}

\begin{proof}[Proof by the formal case analysis]
In this proof $A,B,U$ denote vertex sets. The letters used for ports and stock counts are local to each case. Write $S=\peb_2(H)$. A stack satisfies~\eqref{eq:strong} by definition. Suppose that a split at $x,y$ fails the inequality. By Theorem~\ref{thm:order} its price is exactly $S$. Take a configuration $C$ of size $S-1$ that fails the split.

The point of being just one pebble short is that $C$ pays either double separately. Add a pebble at $y$ and pay $2e_x$. If the new pebble is used, its first move consumes a second pebble at $y$. Keep that second pebble at $y$ and play the other delivery tree for $x$, a contradiction. Interchange $x$ and $y$ for the other double. We can therefore use the sets $A,B,U$ and the disjoint trees of Proposition~\ref{prop:strong-small}. In particular $C(x)=C(y)=0$.

Call the vertices of $U$ \emph{remote}. A \emph{port} is a neighbor of either terminal, distinct from both. The private ports are those of $A$ and $B$. Each side needs at least one, so $|U|\le7$. Partition $U$ into three layers. The \emph{contacts} are adjacent to a port. The \emph{middle vertices} are the remaining vertices adjacent to a contact. Call the rest \emph{deep}. We outline the reductions and give the main estimates for the last cases.

\smallskip\noindent\emph{The order and the threshold.}
Through order ten the counting argument leaves five or six remote vertices. With six there is just one private port on each side, and the proof separates $S<32$ from $S\ge32$. With five there are at most three ports. After excluding a single private port on each side, the only possibility up to symmetry has one private port on one side and two on the other. The exclusions give \code{StrongTen.strongTwo}. At order eleven the diameter-two reduction uses the sites carrying pairs and the initially empty ports, giving \code{DXI.strongTwo}. The threshold argument through $S=19$ ends with five or six remote vertices at $S=19$ and gives \code{Verified19.strongTwo}.

At $S=20$ the last two cases have adjacent terminals of degree three and exactly two remote vertices missing all ports. One of these has just two neighbors, the other such vertex and a contact (\code{Verified20.game}). With five remote vertices, the two private ports on each side force a second vertex of degree at most two with a neighborhood disjoint from the first. The resulting lower bound is $S\ge21$. With six remote vertices, there is one private port on each side and a shared port. The contact cannot meet both private ports and must meet the shared port. Applying the restrictions at both ends leaves enough stock for disjoint deliveries. This closes the threshold in \code{Verified20.strong}.

For $S\ge21$, the reductions in \code{StageXI.narrow}, \code{BoundedXI.combined} and \code{TransferXI.remaining} first eliminate five remote vertices and then bound the stock by counting the pairs that can pass from one layer to the next. They give $33\le S\le58$. With six remote vertices they also give $S\le49$, three contacts and one deep vertex. With seven there are just two ports, one on each side. The port estimates in \code{SevenWays.Crown.originalThree} force three contacts, leaving at least two middle vertices and at least one deep vertex. Thus the possible layer sizes, in order from the contacts outwards, are
\[
                (3,2,2),\qquad (3,3,1),\qquad (3,2,1).
\]
In particular the bounds on $S$ are consequences of the assumed failure.

\smallskip\noindent\emph{Seven remote vertices.}
Write $a,b$ for the ports and $c_i=C(i)$. In the first case let $d,w$ be the two deep vertices. They force $S\ge34$. The route restrictions in \code{ForkSeven.Crown.finish} reduce the case, up to symmetry, to contacts $p,q,r$ with $p$ adjacent to $a$ and $q,r$ adjacent to $b$. For a suitable labeling $u,v$ of the middle vertices, the two transfer bounds are
\[
\begin{aligned}
 c_d+c_w+2c_u+4c_p+16c_a &\le32,\\
 c_d+c_w+2c_v+2c_q+2c_r+16c_b &\le32.
\end{aligned}
\]
Their sum gives $2|C|\le64$, whereas $|C|=S-1\ge33$.

In the second case the routes of length four from the deep vertex $d$ to the terminals must use the same contact $r$. The other contacts $p,q$ meet just $a,b$, respectively, among the ports. No neighbor of $d$ touches $p$ or $q$. Give weight $16$ to the terminals, $8$ to $a,b,p,q$, $1$ to $d$, $2$ to its neighbors and $4$ elsewhere. Write $w(i)$ for the weight of $i$. No move increases the weighted stock.

To bound $S$, put $31$ pebbles at $d$ and one each at $y,p,q$. Discount the first pebble at each of $y,p,q$. The score still cannot increase, since none of these three vertices has a neighbor of greater weight. The score starts at $31$, whereas $2e_x$ needs $32$. Thus $S\ge35$ and $|C|\ge34$. The transfer bounds through $r$ now force $c_a=c_b=0$ (\code{SevenWays.Triple.summarize}).

Returning to $C$ with no discounts, a double delivery through $a$ needs four arrivals at $a$, each from $p$ or $r$. At most one comes from $r$, since four pebbles at $r$ would pay $y$ through $b$ and leave two arrivals for $x$. So the delivery requires collecting either eight pebbles at $p$ or six at $p$ and two at $r$ (\code{SevenWays.Triple.lowerFee}). Thus $\sum_i c_i\,w(i)\ge\min\{64,56\}=56$. Accounting for the stock left after reserving a route through $r$ gives $\sum_i c_i\,w(i)<56$ by \code{SevenWays.Triple.priceCold}. This contradiction is \code{SevenWays.Triple.finish}.

\smallskip\noindent\emph{Six remote vertices.}
In the last case let $d$ be the deep vertex and $u,v$ the middle vertices. The case in which $d$ meets both is excluded by \code{XIHeight.EndRoute.twin}. Hence $d$ is a leaf, say at $u$. Delete $d$ and add $\lfloor C(d)/2\rfloor$ pebbles at $u$. The resulting stock still fails the split, since we can make those moves first in the original graph. It retains both double deliveries, since any excursion into the leaf can be omitted. The proof of \code{XIHeight.EndRoute.finish} excludes the case in which $u$ reaches just one port in two steps through contacts.

It is useful to see how much stock the projection can lose. In the original graph consider a separate test configuration with $31$ pebbles at $d$ and one each at $y,v$. Give the terminals weight $16$, the ports $8$, the contacts and $v$ weight $4$, $u$ weight $2$ and $d$ weight $1$. At $y,v$ count only pebbles in excess of the first. A move out of either discounted vertex loses at least its weight, which is at least the weight of any neighbor. At any other source, twice its weight is at least the weight of the destination. Thus the score cannot increase. It starts at $31$, whereas $2e_x$ needs $32$. Consequently $S\ge34$ and $|C|\ge33$. Write $C'$ for the stock after deleting $d$. If $a=C'(u)$, then
\[
 |C'|+a=|C|+C(u)-\bigl(C(d)\bmod 2\bigr)\ge32.
\]

Suppose then that $u$ reaches two distinct ports in this way. In the projected configuration write $b=C'(v)$ and let $g$ denote the total on the three ports. Write $P,Q,R$ for the three contact stocks in any order. The initial estimates in \code{XIHeight.EndRoute.Plate.TwoLive} are
\[
\begin{gathered}
 10\le a\le13,\qquad b\le7,\\
 32\le 2a+b+P+Q+R+g,\qquad
 g+\lfloor P/2\rfloor+\lfloor Q/2\rfloor+\lfloor R/2\rfloor\le1.
\end{gathered}
\]
A contact adjacent to both $u$ and $v$, carrying $z$ pebbles, would give $z+\lfloor a/2\rfloor+\lfloor b/2\rfloor\le6$. But $P+Q+R+g\le5$ gives $2a+b\ge27$. Since $a\le13$, the sum of the floors is at least six. Thus $z=0$, improving the bound on $2a+b$ to $28$ and forcing the sum of the floors to be at least seven. This excludes a common contact.

If $u$ and $v$ were not adjacent, one of them would have a single neighbor, since there are only three contacts. Delete this leaf as before. If it is $v$, at least $32-a-4\ge15$ pebbles remain. If it is $u$, its neighbor then holds at most five pebbles, as in the proof of Proposition~\ref{prop:strong-small}, so $a\le11$ and again at least $32-11-6=15$ remain. This contradicts \code{FourCore.fourRemote}, which allows at most $14$ pebbles when there are four remote vertices. Hence $u$ and $v$ are adjacent (\code{XIHeight.EndRoute.Plate.mustLink}), and transfers from $v$ to $u$ give $a+\lfloor b/2\rfloor\le14$.

Choose contacts $p,q$ at $u,v$, respectively, and call the third contact $r$. Let $P,Q,R$ now refer to these vertices in that order. To bound the stock that can reach $p$, allow transfers from $v$ to $u$. For the reverse direction reserve eight pebbles at $u$ before sending pairs to $v$. With
\[
 h=\max\left\{\left\lfloor\frac a2\right\rfloor,
      \left\lfloor\frac{a+\lfloor b/2\rfloor-1}{2}\right\rfloor\right\},
 \qquad
 k=\left\lfloor\frac{b+\lfloor(a-8)/2\rfloor}{2}\right\rfloor
\]
the bounds are $P+h\le6$ and $Q+k\le3$.

Now $P+Q+R+g\le5$, so $2a+b\ge27$. Hence $h\ge6$ and $P=0$. Repeating the count gives $2a+b\ge28$, whence $k\ge2$ and $Q\le1$. Since $2a+b\le29$, we have $R>0$. Thus $r$ cannot touch $u$, for the bound on $P$ would also apply to $R$. This leaves $p$ as the only contact at $u$.

We can now improve the projection bound by one, as in \code{XIHeight.EndRoute.Leaf.stronger}. In the original graph put $31$ pebbles at $d$ and one each at $y,q,r$. Discount the first pebble at each of these three vertices. Keep the weights of $x,y,d,u$, give weight $4$ to every neighbor of $u$ other than $d$ and weight $8$ to all other vertices. Neither $q$ nor $r$ meets $u$ or a terminal, so each has weight $8$ and every neighbor has weight at most $8$. The same score argument shows that these $34$ pebbles cannot pay $2e_x$. Hence $|C|\ge34$, giving
\[
            2a+b+P+Q+R+g=|C'|+a\ge33.
\]
Thus $Q+R+g\ge4$, forcing $R=3$, $Q=1$, $g=0$ and $Q+k=3$. An edge from $r$ to $v$ would give $R+k\le3$. An edge to $p$ or $q$ would allow a transfer from $r$, giving $P+h+1\le6$ or $Q+k+1\le3$, respectively. Since $a\ge10$, the pile at $u$ alone accounts for the two arrivals that each of the two ports reached from $u$ can take. No other contact with a pair can touch them, so $r$ meets only the third port. Delete the leaf $r$ and replace its three pebbles by one at that port. The obstruction now has four remote vertices and $|C'|-2\ge33-13-2=18$ pebbles, contradicting \code{FourCore.fourRemote}, which requires only $15$.

This proves the lower bound (\code{FullXI.eleven}). Every ordinary failure at demand two also violates~\eqref{eq:strong}. Theorem~\ref{thm:graph} supplies the upper bound.
\end{proof}

\subsection{Larger targets}

We retain the payment hypothesis of Proposition~\ref{prop:triangle} and allow triangles in $F_m$.

\begin{proposition}\label{prop:clique}
Let $m,b$ be integers with $m\ge\peb_2(H)$ and $b\ge1$. Suppose that every configuration of size $m+b$ permits a payment of cost at most $b$ to any prescribed vertex. If a target $D$ of size $t\ge3$ has
$\peb(H,D)>m+(t-2)b$, then its requests are distinct and form a clique in $F_m$. Moreover, for every triangle $u,v,w$ in this clique, write
$\delta_{uv}=\peb(H,e_u+e_v)-m$, and define $\delta_{vw},\delta_{wu}$ cyclically. There is a configuration of size $m+b$ that fails the triple and admits no payment to $w$ of cost $c$ with $c+\delta_{uv}\le b$. The same configuration works for all three choices of the last vertex of this triangle.
\end{proposition}
\begin{proof}
For any subtarget $D'\le D$ of size $j\ge2$, first pay the other $t-j$ requests at cost at most $b$ each. This is possible by ignoring surplus pebbles. If $\peb(H,D')\le m+(j-2)b$, this strategy would solve $D$ from every configuration of size $m+(t-2)b$. Thus every such subtarget exceeds its corresponding bound. Taking $j=2$ excludes repetitions and proves the clique assertion. For $j=3$ take a configuration of size $m+b$ failing the chosen triple. A payment to $w$ with $c+\delta_{uv}\le b$ would leave at least $m+\delta_{uv}$ for $u,v$, a contradiction. The argument applies to each choice of the last vertex without changing the configuration. The formal statement is \code{HigherDemand.criterion}.
\end{proof}

Retain $m\ge\peb_2(H)$, $b\ge1$ and the uniform payment hypothesis of Proposition~\ref{prop:clique}. Suppose also that $\peb_t(H)\ge m+(t-2)b$ and $t\ge3$. By Corollary~\ref{cor:sparse}, an ordinary failure requires a clique of size $t$ in $F_m$ whose vertices all have degree at most $|V(H)|-6$ in $H$ (\code{HigherDemand.exceptionalClique}). To rule out a failure, suppose that in each triangle we can choose a single vertex $w$, before seeing the configuration, so that every configuration of size $m+b$ permits a payment to $w$ of cost $c$ with $c+\delta_{uv}\le b$. Then $\peb(H,t)\le m+(t-2)b$, and hence $\peb(H,t)=\peb_t(H)$ (\code{HigherDemand.test} and \code{HigherDemand.equality}). For our graph, $F_{47}$ has just one edge, so the test with $b=16$ requires no triangle checks.

\section{How far must a losing pile be?}\label{sec:diamthree}

Throughout this section let $S_t=\peb_t(H)$, $A_t=\peb(H,t)$ and $n=|V(H)|$. We often use that $S_2\ge n+2$ when $n\ge2$. The stock constructed in the proof of Proposition~\ref{prop:ten-diameter} shows this, whatever the diameter of $H$ (\code{Ten.start}). Call a vertex carrying at least two pebbles a pile. Say that $x,y$ are \emph{comparable} if
\[
  N(x)\setminus\{y\}\subseteq N(y)\setminus\{x\}
     \quad\text{or}\quad
  N(y)\setminus\{x\}\subseteq N(x)\setminus\{y\}.
\]
Two vertices are \emph{far apart} if their distance is at least three. The first alternative in part~(ii) below requires the \emph{same} pile for both distances.

\begin{theorem}\label{thm:remote}
Suppose $|C|\ge S_t$ and $C$ fails to meet $D$ of size $t\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item If every pile is within two steps of every requested vertex, then
\[
             n\ge8t+7,\qquad S_t\ge n+8t-6.
\]
\item If $D=e_x+e_y$ with $x\ne y$, then $x,y$ are incomparable. Either some pile is far from both $x$ and $y$, or $n\ge30$ and $C$ has at least fourteen piles, six of them pairwise incomparable and far from a common vertex. In particular the first alternative holds if $n\le29$ or if there are at most thirteen piles.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline and formal verification]
For (i), write $\partial Z=N[Z]\setminus Z$. A useful bound for nonempty sets $I,J$ with disjoint closed neighborhoods is
\begin{equation}\label{eq:walls}
 S_t\ge n+8t-2-|\partial I|-|\partial J|.
\end{equation}
This is \code{TwoWalls.stack_walls}. In the case of failure, \code{Lundberg.Near.smallRegions} supplies two nonempty sets with disjoint closed neighborhoods and boundaries of size at most two. By~\eqref{eq:walls}, \code{CompareTwo.barriers} gives $S_t\ge n+8t-6$. If at most $4(t-1)$ pebbles of $C$ are set aside and the remaining stock cannot pay some requested vertex, then it has at most two pebbles at every vertex (\code{CompareTwo.residual}). Together these bounds give $2|C|+19\le3n+8t$ by \code{NearMass.improved}. Combining the inequalities gives $n\ge8t+7$ (\code{CompareTwo.localLimit}).

For (ii), the two gate sets in the proof of Proposition~\ref{prop:strong-small} are nonempty, since both doubles are payable. Thus $x,y$ are incomparable. Suppose each pile is within two steps of at least one target. It cannot touch either target. Indeed, sending one pebble there would leave the other target payable by one of its two disjoint payment trees, using the substitution in Proposition~\ref{prop:strong-small}. For each pile choose an intermediate vertex on a two-step route to a target. The intermediate vertices are empty and distinct, and the piles have size two or three. To see why two pairs cannot feed a common intermediate vertex, send the first pair to it. The resulting stock still fails the split and has at least $S_2-1$ pebbles. The one-pebble addition argument in the proof of Theorem~\ref{thm:strong-orders} applies at every order, so both doubles are still payable (\code{OneMove.robust}). In a double delivery to the opposite terminal, neither tree can use the intermediate pebble, since its first move could be redirected to the first terminal. The route argument of \code{OneMove.pairs} lets us reserve the remaining pair for the first terminal while retaining one payment to the opposite terminal.

We may also arrange for the piles to be pairwise incomparable. If the neighbors of $u$ other than $v$ also neighbor $v$, reassign all pairs at $v$ to $u$, where both $u$ and $v$ are piles. This is a change of initial configuration. Any successful delivery from the new stock would give one from the old stock by the rerouting argument of \code{Mixed.compress}. The total is unchanged and the set of pile sites strictly decreases. Both targets remain empty.

For this reduced stock let $m$ count the piles of size three and let $r$ count empty vertices other than the two targets and the chosen intermediates. Counting, with $C$ denoting the original stock, gives $|C|+r+2=n+m$. Since $|C|\ge S_2\ge n+2$, we have $m\ge r+4$. The boundary estimates in \code{Mixed.Cover.seven} force at least seven triples. The proof of \code{Mixed.Cover.fourteen} uses the empty boundaries of the occupied components. With too few piles, two donors can send a pebble each through a shared neighbor to raise a third triple to four, paying one target while leaving a payment for the other. The formal case analysis rules out fewer than fourteen piles. Their distinct intermediates and the two targets give $n\ge30$.

Finally \code{Mixed.shortList} forces six triples of the reduced stock far from a common vertex. Their sites were piles of $C$, and are pairwise incomparable by construction. This proves~(ii) (\code{Mixed.forkTwoFull}).
\end{proof}

\subsection{Comparable neighborhoods and matchings}

For each vertex $v$ consider the set of vertices far from $v$. We ask that any two distinct members of this set be comparable. The direction of inclusion may depend on the pair. In diameter three, the special case where each such set has size at most one says that the pairs at distance three form a matching.

\begin{theorem}\label{thm:matching}
Suppose that for every vertex $v$, any two distinct vertices at distance at least three from $v$ are comparable. Then $A_2=S_2$ at every order. If $\diam H\ge3$, then also
\[
                  A_t=S_t\qquad (t\ge1,\ n\le4t+4).
\]
If $\diam H=3$ and the pairs at distance three form a matching, then
\[
 S_2\le n+17,\qquad A_t\le S_2+8(t-2)\quad(t\ge2).
\]
In this matching case $S_2\le20$ implies $A_t=S_t$ for every positive $t$.
\end{theorem}

\begin{proof}[Proof outline and formal verification]
A failure at demand two has distinct destinations. Both alternatives of Theorem~\ref{thm:remote}(ii) contradict comparability. In the first the common vertex is a pile. In the second one may choose any two of the six piles. This proves \code{Mixed.orderedAllTwo}.

For $n\le4t+4$ in diameter at least three, \code{Mixed.parityFork} gives a similar alternative on the original stock and target. Either a pile is far from two incomparable requested vertices or a requested vertex is far from two incomparable piles. Again both are impossible.

Here is the reduction behind this alternative. The proof first removes requests already satisfied and combines requests at comparable sites, preserving failure (\code{Mixed.normal}). It applies the preceding compression to the remaining piles. If neither alternative holds, each pile is within two steps of at least one of any two distinct remaining destinations. Likewise each destination is far from at most one remaining pile. Remove payments costing at most four until none is possible. If $b$ requests remain and the unused stock is $U$, then
\[
                       |U|+4t\ge S_t+4b .
\]
The case $b=1$ is excluded by \code{Mixed.singleEnd}. For a remaining stack, \code{Mixed.largeHub} rules out the one possible distant pile. In the other cases the empty intermediate vertices and the groups of triples feeding them give the payments in \code{Mixed.closePayments}. The combined argument is \code{Mixed.parityQuarter}, giving the asserted equality by \code{Mixed.orderedParity}.

Now assume diameter three and the matching condition.

Given $n+9$ pebbles, one may pay a single request at cost at most eight. If the unique possible distant vertex has eight pebbles, use a shortest path. Otherwise discard its at most seven pebbles and apply the close-pile count of \code{Mixed.Block.exclusion}. Starting with $n+17$ pebbles we may therefore pay twice to the same vertex (\code{Mixed.stackTwoCeiling}). For the bound on $A_t$, pay $t-2$ requests successively and use $A_2=S_2$. Before the last single payment at least $S_2+8\ge n+10$ pebbles remain. The bound on $A_t$ is \code{Mixed.uniform}.

The sharper comparisons in \code{Mixed.atLevel} use a first payment to one of two distinct requested vertices. For $t\ge3$ they give equality if
\[
 S_2+8t\le S_t+17,\quad\text{or if}\quad
 3n<2S_t+6\ \text{ and }\ S_2+8t\le S_t+20.
\]
Since $S_t\ge8t$ and $n+2\le S_2$, the case $S_2\le20$ leaves only the boundary $n=18$, $t=3$. The proof of \code{Mixed.sparseAll} handles this boundary separately. In the absence of a payment costing at most four, the only possible distribution has eight triples, eight distinct empty intermediate vertices and the two empty targets. A third distinct destination would be an intermediate vertex and could be paid directly from its adjacent pile. For a demand $2e_x+e_y$, three disjoint payments to $x$ would have to avoid every last step that could be redirected to $y$. The resulting weight bound in \code{Mixed.Block.third} excludes this possibility.

\end{proof}

For graphs of diameter three satisfying the comparability hypothesis, the order bound for all demands can be raised to $18$. By \code{Mixed.orderedShape}, a failure through order $18$ would have
\[
  n=18,\quad t=3,\quad |C|=S_3=24,\quad S_2\in\{21,22\},
  \qquad D=2e_x+e_y\quad(x\ne y).
\]
The lemma \code{Mixed.orderedShared} gives a payment to $x$ costing four. Write $U$ for the remaining twenty pebbles. They cannot pay the split, and neither destination can be paid from $U$ at cost at most four. Each empty site of $U$ other than $x,y$ is adjacent to both destinations or to neither.

On the other hand $C$ pays three at $x$. None of these three disjoint deliveries can be redirected to $y$, since the other two would still pay $2e_x$. In the resulting restricted paths, \code{Mixed.Lane.dry} and \code{Mixed.laneContradiction} force each delivery to use an initial pair at a site with just one pebble left in $U$. Select one such pair per delivery. At a site used by $r\ge2$ of these pairs, at least $2r-1$ pebbles were removed. For $r=1$ the lemma \code{Mixed.noShavings} excludes removal of just one. Thus twice the number removed is at least $3r$ in either case. Summing gives $8\ge9$, proving \code{Mixed.orderedEighteen}.

Combining this with \code{Mixed.parityWindow}, only $t=3$ remains to be tested at orders $19$ and $20$, and only $t=3,4$ at order $21$. These reductions require the comparability hypothesis.

\paragraph{A second neighborhood condition.}
The order restriction in Theorem~\ref{thm:matching} can be removed if we also control the common nonneighbors of an incomparable pair.

\begin{proposition}\label{prop:outside}
For each incomparable pair $x,y$, suppose that every vertex is within distance two of at least one of $x,y$ and that the vertices outside $N[x]\cup N[y]$ are pairwise comparable. Then $A_t=S_t$ for every $t\ge1$.

If the complement of $H$ has no four-cycle, even with chords, a pointwise statement holds. Whenever a stock can place $t=|D|$ pebbles on each requested vertex separately, it solves $D$.
\end{proposition}

For the strong price bound when the complement has no four-cycle, the case of a chain of neighborhoods and the reduction to an antichain of requested sites, see~\cite[Theorems~10, 13 and~19]{AppozaiLarge}. The second assertion here tests a single stock, which may have fewer pebbles than the price bound.

\begin{proof}[Proof outline and formal verification]
First suppose $C$ pays the stack of size $t$ at each requested site separately, all requested sites start empty and $C$ has exactly $t$ disjoint pairs. We show that $C$ solves $D$ on any graph. Write $p(v)=\floor{C(v)/2}$ and $r(v)=C(v)-2p(v)$. For every set $Z$ of vertices we have
\[
             \sum_{v\in Z}(D(v)+r(v))
                \le\sum_{v\in N[Z]}(p(v)+r(v)).
\]
In the notation of the cut capacity in~\cite[\S3]{AppozaiLarge}, take $A=V\setminus N[Z]$ and $B=V\setminus Z$. The inequality above says that the capacity is at least $t$. We give the argument for the present stock.

Choose a requested $x\in Z$ if there is one. Score two per pebble at $x$, two per pair elsewhere in $Z$, one per pebble in $N[Z]\setminus Z$ and one per pair outside $N[Z]$. No move increases the score. Its initial value $t+\sum_{N[Z]}(p+r)-\sum_Z r$ must reach at least $2t$. If $Z$ contains no request the inequality is immediate.

For sufficiency, induct on the stock size, assuming only the cut inequalities, equality for the full set and empty requested sites. If demand remains, take a pile $i$ and a minimal tight set $Z$ with $i\in N[Z]$. The whole vertex set is tight. For tight sets $Z_1,Z_2$ covering $i$ in this sense, add their inequalities and compare with those for their union and intersection. Since $N[Z_1\cap Z_2]\subseteq N[Z_1]\cap N[Z_2]$, both new sets must be tight and the difference between these two neighborhoods has zero $p+r$ weight. Thus $i\in N[Z_1\cap Z_2]$ since $p(i)>0$. Some neighbor $j$ of $i$ in $Z$ satisfies $D(j)+r(j)>0$. Otherwise deleting $Z\cap N[i]$ loses at most $r(i)$ on the left but at least $p(i)+r(i)$ on the right. Send one pebble from $i$ to $j$, setting it aside if requested. Otherwise it joins an odd stock there. In either case the right weight at $i$ and the left weight at $j$ each decrease by one. Every tight set covering $i$ contains $j$, so all inequalities persist. This preserves the induction hypotheses and reduces the stock size (\code{Mixed.Routing.exactPairs}).

For the first assertion, apply the request reduction and pile compression of Theorem~\ref{thm:matching} to a putative failure. The remaining requests are at empty, pairwise incomparable sites. Write $b$ for the remaining demand and $C$ for the current stock. It can pay a stack of size $b$ at each requested site separately. By \code{Mixed.evenReserve}, if $m\ge0$ is an integer and $C(i)\ge2mb+2$, removing $2m+2$ pebbles from $i$ preserves these guarantees for stacks of size $b-1$ at sites distinct from $i$.

Taking $m=0$ allows a direct payment from any pile adjacent to a requested site. A single remaining destination is covered by its stack guarantee. Otherwise, when no direct payment is possible, choose two distinct destinations. Every pile lies outside both closed neighborhoods. By compression and the second hypothesis at most one pile remains. If it holds at least $2b+2$ pebbles, the first hypothesis permits a payment costing four, and $m=1$ preserves the stack guarantees. After either kind of payment the unused stock has no new pile sites, so the argument repeats. If the sole pile holds fewer than $2b+2$ pebbles, there are exactly $b$ pairs, since each pebble delivered to an empty site requires a distinct initial pair. The exact-pair argument then finishes the proof (\code{Mixed.Routing.allDemands}).

For the pointwise assertion, first reserve any occupied requests. Each reservation disrupts at most one tree in each separate stack delivery. Make direct payments as above. If all requests are paid we are done. If just one destination remains, its stack guarantee suffices. Otherwise choose two remaining destinations. They have at most one common nonneighbor outside the pair, since two would give a four-cycle in the complement. Thus at most one pile remains, without compression. Every neighbor of this pile is adjacent to a destination, so the same four-pebble and exact-pair arguments apply (\code{Mixed.Crown.squareFree}).
\end{proof}

\subsection{A dominating clique}

A clique $W$ is dominating if each vertex outside it has a neighbor in it. Under the leaf hypothesis below, if the vertices outside $W$ are independent, the $k$ vertices of $W$ are precisely the cut vertices. In this case the formula for $S_1$ follows from~\cite[Theorem~18(1)]{AGHsplit}. When every block is a clique, the stack prices also follow from~\cite[Corollary~10]{CHHM}. We allow arbitrary edges outside $W$ and treat distributed targets.

\begin{theorem}\label{thm:pendant}
Let $W$ be a dominating clique of size $k$. For every target $D$ of positive size $t$,
\[
              \peb(H,D)+s(D)+5\le n+k+8t.
\]
If $k\ge2$ and for each $w\in W$ there is a leaf $\ell_w\notin W$ with $N(\ell_w)=\{w\}$, then $H$ has diameter three, $S_t=n+k+8t-6$, and both target inequalities hold for all positive demands.
\end{theorem}

\begin{proof}
Start with $n+k+8t-s(D)-5$ pebbles. If a requested vertex is occupied, reserve one pebble there. Induction applies to the remaining target, since reducing $t$ by one reduces the bound by at least seven. Otherwise let $a$ be the number of requested vertices in $W$. Move every available pair off $V(H)\setminus W$ to a chosen neighbor in $W$. At least $s(D)-a$ of the outside vertices were empty. Thus the stock now in $W$ has size at least
\[
 \left\lceil\frac{n+k+8t-s(D)-5-(n-k-s(D)+a)}2\right\rceil
       = k+4t-\floor{(5+a)/2}.
\]
It contains at least $2t-\floor{(5+a)/4}$ pairs. Within the clique a pair suffices for one request in $W$, and two pairs suffice for one outside it. If $a\ge1$ then $\floor{(5+a)/4}\le a$, as required. If $a=0$ we need only consider the case of exactly $2t-1$ pairs. Equality forces all $k$ clique vertices to have odd stock. Reserve the unpaired pebble at a neighbor of a requested vertex. One pair and this pebble pay the first request, leaving two pairs per remaining request.

Choose a leaf at each clique vertex and distinguish two of the leaves $p,q$. For a lower bound at $p$ put $8t-1$ at $q$, three at each of the other $k-2$ chosen leaves, and one at each of the $n-2k$ vertices outside the chosen leaves and $W$. This gives $n+k+8t-7$ pebbles. Fold each chosen leaf except $p$ into its neighbor by transferring all its pairs there and ignoring any remainder. Every move projects to a legal move, no change or a decrease. In the folded configuration count twice the stock at $p$, the stock at its neighbor and the number of pairs elsewhere. The score starts at $2t-1$, cannot increase and must reach $2t$ for success. This gives the matching lower bound. Finally the two leaves are three steps apart and domination gives the diameter upper bound. The formal statements are \code{Pendants.upper}, \code{Pendants.completeResult} and \code{Pendants.geometry}.
\end{proof}

\subsection{Restrictions without neighborhood hypotheses}

On any graph, if $S_t\le8t$ for some $t\ge1$, the comparability condition holds. In diameter three this also follows from the interval characterization in~\cite[Theorem~2]{AppozaiLinear}. Every vertex lies on a shortest path between the ends of each diametral pair, so no vertex can have two others at distance three. We give a direct argument. If $x,y$ are both far from $i$ and $z\ne y$ neighbors $x$ but not $y$, then $z$ is outside both $N[i]$ and $N[y]$. A stock of $8t-1$ at $y$ and one at $z$ cannot deliver $t$ to $i$. In a delivery tree for one pebble at $i$, assign a leaf at depth $j$ weight $2^{-j}$. These weights sum to one. The leaves at $y$ have depth at least three. The one possible leaf at $z$ has depth at least two. If it has depth two, its sibling subtree must deliver another pebble to $z$. This costs at least four from $y$ because $y$ and $z$ are nonadjacent. The other subtree at the root also costs at least four from $y$. Thus the $t$ trees would need at least $8t$ pebbles from $y$ in this case. If every leaf has depth at least three, $8t$ leaves in total could suffice only if all have depth exactly three. But the sibling of the leaf at $z$ would then be a leaf at $y$. A move consumes two pebbles at the same vertex. This proves the restriction in \code{Mixed.tightOrd}. For diameter at least three and $n\le4t+4$, a failure $A_t>S_t$ requires $S_t\ge8t+1$ (\code{Mixed.floorGeneral}).

\paragraph{A restriction at every stack size.}
An ordinary failure at demand two imposes a condition on the entire sequence of stack prices. On any graph,
\begin{equation}\label{eq:all-stacks}
     A_2>S_2 \quad\Longrightarrow\quad S_k\ge8k+2
                      \qquad(k\ge1).
\end{equation}
In particular $S_2\ge18$. For graphs of diameter at least three, either of the conditions
\begin{equation}\label{eq:two-three}
 S_2\le17\qquad\text{or}\qquad S_2\le18\ \text{ and }\ S_3\le25
\end{equation}
implies $A_t=S_t$ for every $t\ge1$.

\begin{proof}[Proof from the formal estimates]
Suppose $S_k\le8k+1$ for some $k\ge1$. The formal proof of \code{Mixed.Apex.priceTwo} handles the one unit of slack left by the preceding argument. In a failed split at size $S_2$ the distance and neighborhood restrictions force a pile $i$ far from both destinations. Each other pile is adjacent to $i$ and holds just two pebbles. Each destination has a unique private neighbor. The proof counts pairs that can reach these neighbors, also counting the singletons that allow a payment from $i$ at reduced cost. Even after deletion of one pebble, each double can still be paid separately. Indeed, add one pebble at the other destination and use the argument of Theorem~\ref{thm:strong-orders}. Applying the two counts after deletion gives enough disjoint payments for the split. This gives~\eqref{eq:all-stacks} by contraposition (\code{Mixed.Apex.floor}).

For the passage to higher demands assume $\diam H\ge3$. The second estimate, \code{Mixed.Apex.step}, under the same hypothesis on $S_k$, is
\[
              A_b\le\max\{S_b,A_{b-1}+7\}\qquad(b\ge3).
\]
Its proof considers a stock with no payment of cost at most seven to any requested vertex. After combining comparable requests, two incomparable destinations would have to remain. The bound on $S_k$ leaves at most two vertices far from any one vertex. The formal counting argument forces a single pile far from both destinations and excludes any other occupied site. But $2^{\diam H}k\le S_k\le8k+1$ forces diameter three. A pile of size at least $S_b\ge8b$ pays all $b$ requests along shortest paths.

If $k\ge2$, $S_k\le8k+1$ and $A_k=S_k$, then $A_b=S_b\le8b+1$ for all $b\ge k$. Indeed, among $k$ disjoint deliveries to a single vertex from $S_k<9k$ pebbles, one costs at most eight. Paying it first gives $S_{k+1}\le S_k+8$. Also $A_k+7\le8(k+1)\le S_{k+1}$. The second estimate now gives equality at $k+1$, and induction proves the claim (\code{Mixed.Apex.above}).

For $S_2\le17$ start at $k=2$. In the second case of~\eqref{eq:two-three} use $k=3$ to obtain $A_2=S_2$. If $S_3=25$, then $A_2+7\le25$ gives $A_3=S_3$, so the induction applies. If $S_3\le24$, comparability follows from the argument for tight stack prices. Moreover $n+2\le S_2\le18$ and $\diam H=3$. The order-eighteen result applies. These two criteria are \code{Mixed.Apex.allDemands} and \code{Mixed.Apex.twoThree}.
\end{proof}

Now suppose only that $\diam H=3$. We can dispense with the test of $S_3$ if we test split pairs directly.

\begin{theorem}\label{thm:eighteen}
Let $\diam H=3$. If $S_2\le18$, then
\[
   A_2=S_2\quad\Longleftrightarrow\quad A_t=S_t\text{ for every }t\ge1.
\]
If equality fails at any demand under this hypothesis, then $A_2>S_2$ and
\[
                     S_t=8t+2\qquad(t\ge2).
\]
If $S_2\le19$ and the first ordinary failure occurs at $t\ge3$, then $S_t-S_{t-1}\le7$.
\end{theorem}

\begin{proof}
A delivery tree to $x$ using an odd number of initial pebbles at $i\ne x$ can be shortened if one more pebble is available at $i$. Starting at the root, descend into a subtree with odd usage at $i$ until the move under consideration consumes two pebbles at $i$. We must encounter such a move before reaching a leaf at $i$. Its two input trees use an odd number at $i$ in total, so they cannot both be single leaves. Replace them by two initial pebbles at $i$. This uses at most one extra pebble there and strictly fewer leaves in all (\code{Mixed.Arc.prune}).

Suppose $S_2\le18$. We claim that from any $20$ pebbles one can pay a given request at cost at most eight. Otherwise each site holds at most seven, by the diameter bound. Since $n+2\le S_2$, some site $i$ holds at least two. Remove two there if its occupancy is odd, and otherwise remove one there and one at another occupied site. The remaining $18$ pebbles have an odd count at $i$ and pay the double request. The two disjoint trees must each use nine pebbles, exhausting the stock of $18$. One uses an odd number at $i$. The request cannot be at $i$, and restoring a spare pebble there shortens that tree, a contradiction (\code{Mixed.Arc.single}).

Starting at $S_2\le18$ and paying one request at a time gives $S_t\le8t+2$ for $t\ge2$. Now assume $A_2=S_2$. The same induction gives $A_t\le8t+2$. A failure $A_t>S_t$ at $t\ge3$ would imply $S_t\le8t+1$. If $S_t=8t$, the comparability condition holds and $n\le16$, so \code{Mixed.orderedEighteen} gives equality. If $S_t=8t+1$, apply \code{Mixed.Apex.step} with $k=b=t$. Since $A_{t-1}+7\le8t+1$, this too gives equality. This proves the equivalence. Thus any failure forces $A_2>S_2$, and~\eqref{eq:all-stacks} gives the matching lower bound for all $t\ge2$ (\code{Mixed.Arc.reduce} and \code{Mixed.Arc.line}).

Finally let $S_2\le19$ and fix distinct requests $x,y$. We can pay at least one of them for at most eight out of any $20$ pebbles. Indeed, if neither admits such a payment, then $n\le17$ and each site holds at most seven pebbles. As above, select $18$ pebbles with an odd number at a site $i$ where a spare is available. Add a marked pebble at $y$. Pay twice at $x$. If a tree uses the marker, the sibling subtree of the marked leaf pays $y$ without it. We thus have two disjoint payments from the $18$ pebbles, each to $x$ or $y$. The same odd-count argument applies. For $t\ge3$ we have $S_t\ge8t\ge24$. A stack costs at most $S_t$ and any other target has two distinct destinations, so $A_t\le\max\{S_t,A_{t-1}+8\}$ (\code{Mixed.Arc.nineteen}). At a first failure $A_{t-1}=S_{t-1}$, so $S_t-S_{t-1}\le7$ (\code{Mixed.Arc.drop}).
\end{proof}

\begin{proposition}\label{prop:surplus}
Let $\diam H\ge3$. Suppose $|C|\ge S_t$ and $C$ fails to meet $D$ of size $t>0$. There is a nonempty subtarget $B\le D$ of size $b$ with
\[
  \peb(H,B)>|C|-4(t-b),\qquad
  8(t+b)+3s(B)\le3n+\sum_{v\in F(B)}(2C(v)-3)_+,
\]
where $F(B)$ consists of the vertices at distance at least three from every vertex of the support of $B$.
\end{proposition}
\begin{proof}
Pay requests one at a time from disjoint parts of the stock whenever the cost is at most four. The unpaid part $B$ is nonempty, and the unused configuration $U$ fails on $B$ with $|U|\ge|C|-4(t-b)$. This gives the first assertion. Every requested vertex of $B$ is now empty. A pile outside $F(B)$ has at most three pebbles, is at distance two from some request, and needs its own empty intermediate vertex on that route. Otherwise the request is payable at cost at most four. Each pile together with its intermediate vertex contributes at most six to $2|U|$. Each remaining vertex contributes at most three, apart from the excess at vertices of $F(B)$. Thus
\[
 2|U|+3s(B)\le3n+\sum_{v\in F(B)}(2U(v)-3)_+ .
\]
Use $U\le C$ and $|C|\ge8t$. This argument is \code{Mixed.generalThree}.
\end{proof}

Under the hypotheses of Proposition~\ref{prop:surplus} there is also a bound counting only the surplus above one on the distant vertices. When $n\le4t+4$ we may find a subtarget $B\le D$ of size $b\ge2$ for which
\[
  \peb(H,B)>|C|-4(t-b),\qquad
  n+\sum_{v\in F(B)}(C(v)-1)_+\ge4t+b+s(B)+2 .
\]
In particular a pile of the original stock is at distance at least three from every destination of $B$. The subtarget may differ from the one above. In \code{Mixed.jointScreen}, after the cheap payments are removed, the proof reduces the stock at the distant sites to at most one and charges the loss to the displayed sum. The remaining piles use distinct empty intermediates. Counting those intermediates together with empty neighbors shared by triples gives the estimate, with the alternative $|C|+5\le n+4t$. This alternative is impossible since $|C|\ge8t$ and $n\le4t+4$. The conclusion is \code{Mixed.jointWitness}.

\begin{proposition}\label{prop:far-piles}
Let $\diam H=3$. Suppose $|C|\ge S_2$ and $C$ fails a split at distinct $x,y$. Assume that each pile is three steps from both targets, every neighbor of each pile is empty, and each neighbor of either target has even stock. Then
\[
   \sum_v\floor{C(v)/2}\ge10,\qquad
   |\{v:C(v)\ge2\}|\ge5.
\]
\end{proposition}
\begin{proof}[Proof outline and formal verification]
The boundary argument of \code{TwoWalls.Far.nine} gives at least nine pairs. The equality case requires each terminal to have just one private neighbor. Call a neighbor of a pile usable if it has a two-step route to a terminal. Exactly three such vertices occur, each accessible to three initial pairs, with disjoint sets of donors. Four disjoint payment trees for one private neighbor force an additional, unusable vertex adjacent to every pile. The exchange in \code{TwoWalls.Far.completeNine} uses this vertex and an odd pebble to complete the second payment. This proves \code{TwoWalls.Far.tenAll}. For the remaining steps we abbreviate the namespace \code{TwoWalls.Far} to \code{Far}.

If at most three piles occur, the reductions in \code{Far.threeOrMore} force three piles of sizes $13,5,5$. The closed neighborhoods of the largest pile and either smaller one are disjoint. Outside their two open neighborhoods the bound in \code{TwoWalls.limit} permits at most $2\cdot10+2-16=6$ vertices with even stock. Yet the targets, two private neighbors of each and a neighbor of the third pile give seven such vertices (\code{Far.sevenOutside}). This proves the four-pile bound by \code{Far.noTrio} and \code{Far.fourPiles}.

For exactly four piles the formal case analysis in \code{Far.fourLeft} reduces the possibilities to eleven or twelve pairs. At eleven pairs, the largest pile has size $12$ or $13$, or the four sizes are $(6,6,6,5)$, $(7,6,6,4)$ or $(7,6,6,5)$. At twelve pairs the largest pile has size $12$ or $13$, or all four sizes lie in $\{6,7\}$. The reductions in \code{Far.afterColumns} and the exclusions in \code{Far.noFourLeft} cover these cases.

For example, consider four sevens. The proof finds a private neighbor $p$ of one terminal and a pile $i$ such that every payment $T$ from the stock to $p$ satisfies
\[
       2\sum_v\floor{T(v)/2}+T(i)\ge8 .
\]
In this case four disjoint payments to $p$ are available. Summing gives at least $32$, but the original stock supplies at most $2\cdot12+7=31$. Here we used the superadditivity of the pair count. The full deduction is \code{TwoWalls.deliverAllRemoteFour}.
\end{proof}

For sufficiently large independent piles we can also dispense with the neighborhood restrictions. In diameter at most three, a stock of size at least $\max\{16,S_2\}$ supported on at most four pairwise nonadjacent vertices, each carrying at least four pebbles, meets every target of size two (\code{TwoWalls.Blocks.independentTwo}). In this statement no additional singletons are allowed.

One might try to shorten the routes in Figure~\ref{fig:graph} while preserving the two incompatible pairings. The following restriction on this approach does not require the diameter hypothesis.

\begin{proposition}\label{prop:short-paths}
Take four sources $a_i$, four intermediate vertices $b_i$ and four gates $g_i$ indexed cyclically modulo four. Require edges $a_i b_i$, $b_i g_i$, $b_{i+1}g_i$ and edges from $g_i$ to $x$ for even $i$, to $y$ for odd $i$. Allow arbitrary additional edges and vertices. If $|C|\ge S_2$ and $C$ consists of at least four pebbles at each source and nothing else, then $C$ pays the split. More generally, if $|C|\ge S_2$, $C$ contains these four groups of four and fails the split, then all fourteen labels are distinct, there is stock off the sources, and
\[
          4\le C(a_i)\le6,\quad S_2\ge21,\quad
          \max_i C(a_i)=6\ \Longrightarrow\ S_2\ge24 .
\]
The four groups must be disjoint even if source labels coincide.
\end{proposition}
\begin{proof}[Proof outline and formal verification]
Reserve four pebbles on each of the two sources feeding a gate for $x$. These eight pay $x$, so the complement $F$ must fail at $y$. For any vertex $v$, adding $F(v)+1$ pebbles at $v$ still cannot pay a double at $y$. Otherwise both delivery trees would use at least $F(v)+1$ pebbles at $v$, more than the $2F(v)+1$ available. Hence $S_2\ge |F|+F(v)+2$. Taking $v$ in turn at the sources left in the complement gives the upper bound six once the labels are distinct. The path analysis in \code{CrossbarThree.residual} proves the restrictions on labels, stock and $S_2$, and \code{CrossbarThree.fourPiles} gives the first assertion. More generally, let $m\ge0$ and start with a stock $C$ of at least $S_{m+2}$ pebbles. Suppose one can reach a configuration containing the other $m$ requests together with four disjoint groups on the sources, each of size at least four, whose combined size is at least $|C|-8m$. Then the four groups suffice for the split while the other $m$ requests remain covered (\code{CrossbarThree.Shift.continuation}).
\end{proof}

\subsection{What has to be checked at higher demand}\label{sec:first-demand}

A first failure at higher demand places a restriction on all earlier stack prices. Suppose $A_{t-1}=S_{t-1}$ but a target $D$ of size $t\ge2$ has price greater than $S_t$. Write $\Delta=S_t-S_{t-1}$ and $s=s(D)$. Then, in any diameter,
\begin{equation}\label{eq:first}
                    S_k\ge k(\Delta+1)+s-1\qquad(1\le k\le t).
\end{equation}

Appozai proves the stronger rooted inequality~\cite[Theorem~5(2)]{AppozaiLarge}, with the price at any requested vertex in place of $S_k$. The hypothesis there on one-unit deletions follows from $A_{t-1}=S_{t-1}$. We include a direct proof of~\eqref{eq:first}.

\begin{proof}
Choose a stock $C$ of size $S_t$ failing on $D$. Every payment from $C$ to a requested vertex costs at least $\Delta+1$. Otherwise at least $S_{t-1}$ pebbles remain, sufficient for the remaining requests.

Fix a requested vertex $x$. Place a marked pebble at each of the other $s-1$ requested vertices. These pebbles make no pair, so $S_k\ge s$. Add $S_k-(s-1)$ pebbles selected from $C$, possible since $S_k\le S_t$. The combined stock pays $k$ at $x$.

Each of the $k$ disjoint delivery trees contains an unmarked payment to a requested vertex. If no leaf is marked, use the whole tree. Otherwise take a deepest marked leaf. Its sibling pays the same vertex. This sibling cannot itself be a marked leaf, since only one pebble there was marked. Nor can it have a marked descendant, by the choice of depth. Thus each tree uses at least $\Delta+1$ original pebbles. There were only $S_k-(s-1)$ of them, proving~\eqref{eq:first} (\code{TwoWalls.Marked.needed}).
\end{proof}

Return to diameter three. Write $L_j=S_j-8j$ for the excess over the diameter bound. This quantity is nonnegative. It need not be assumed constant. Questions about the growth of $S_j$ alone are distinct from the ordinary inequality studied here.

Here is a lower bound on growth which applies in any diameter. For $b=1$ the estimate below follows from the rooted pair amplification lemma of Appozai~\cite[Lemma~11]{AppozaiLarge}. We allow any initial demand $b\ge1$. Suppose $C$ fails to put $b$ pebbles on $x$, and $C(i)\ge2mb$ at some $i\ne x$, where $m$ is a nonnegative integer. Then
\begin{equation}\label{eq:refund}
                     S_{b+k}\ge |C|+1+(2m+2)k\qquad (k\ge0).
\end{equation}
To see the extra two in the slope, first suppose a stock delivers $q\ge1$ pebbles to $x$ and has at least $2mq+2$ at $i\ne x$. We can remove $2m+2$ at $i$ and still deliver $q-1$ (\code{Mixed.evenReserve}). Induct on $q$, the case $q=1$ being immediate. Take disjoint delivery trees, each minimal under deletion of initial pebbles. Fix one of them. If it uses at least $2m+2$ leaves at $i$, discard it. If it uses at most $2m$, reserve it and apply induction to the other trees, since at least $2m(q-1)+2$ remain at $i$.

In the remaining case this tree uses exactly $2m+1$ leaves at $i$. By oddness some leaf at $i$ has a sibling that is not a leaf. That sibling subtree delivers to $i$ without using any leaf at $i$, since otherwise keeping such a leaf would shorten the tree. Retain this subtree and discard the rest of the tree. Its delivery replaces the one pebble at $i$ that the other trees might lack.

Now add $(2m+2)k$ pebbles at $i$. For $1\le j\le k$ we have $C(i)+(2m+2)j\ge2m(b+j)+2$. Thus a delivery of $b+k$ would give one of $b$ from $C$ by $k$ successive removals (\code{Mixed.evenRefund}). This proves~\eqref{eq:refund} (\code{Mixed.evenGrowth}).

In particular, if $|C|=S_b-1$ and $C(i)\ge6b$, then $S_{b+k}\ge S_b+8k$ by \code{Mixed.eightGrowth}. At diameter three with $n\le21$ and $b\ge4$, part~(i) below supplies the reverse inequality. Call a target \emph{affordable} at $p$ if its price is at most $p$.

\begin{theorem}\label{thm:envelope}
On a graph of diameter three with $n\le21$, the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $L_{j+1}\le L_j$ for $j\ge4$.
\item If $u\ge0$ is an integer and $A_j\le8j+u$ for $j=2,3,4$, then $A_t\le8t+u$ for every $t\ge2$.
\item Fix $t\ge2$. Suppose $L_b\le L_t$ whenever $2\le b\le\min(t,4)$. Then a target $D$ of size $t$ is affordable at $S_t$ provided every subtarget of each indicated size $b$ is affordable at $S_b$.
\[
 b=2,\qquad b=3\ \text{if } n\ge16,\qquad b=4\ \text{if } n\ge20.
\]
\end{enumerate}
\end{theorem}

For part~(i), the increment bound in~\cite[Theorem~4(2)]{GrowthThree} applies when $7(n-1)<24(j+1)$ or $6j+18>4n-7$. In the stated range this leaves only $j=4$ and $n\in\{19,20,21\}$. We treat all orders in the range by a payment estimate that also applies to distributed targets. Part~(iii) is immediate for $t=2$, for $t=3$ when $n\ge16$, and for $t=4$ when $n\ge20$, since $D$ itself then has one of the indicated sizes.

\begin{proof}[Proof by reduction to smaller targets]
The key estimate, \code{PaymentFloor.universal}, holds at every order. A configuration of size at least $S_b$ failing on $B$ of size $b\ge2$, with no payment costing at most eight to any requested vertex, forces
\[
               n\ge4b+2+s(B)\ge4b+4 .
\]
The final inequality uses the impossibility of failure for a stack. The formal proof counts the capacity on routes to a requested vertex, allowing a delivery tree to change its last destination.

For a price estimate one must also handle stocks below the stack price at the current demand. The step used here is \code{PaymentFloor.stepPrice}. For $b\ge2$, assume either $n\le4b$ or $n=4b+1$ with $3\nmid b$. A bound $p$ on $S_{b-1}$ and on the prices of all one-unit deletions of $B$ then gives $\peb(H,B)\le p+8$. For $b=5$ this covers $n=21$, and for $b\ge6$ the first condition suffices. Apply the step to stacks to obtain (i), which is \code{PaymentFloor.nonincrease}. For (ii) take $p=8(b-1)+u$ and induct from $b=5$. The formal statement for a single target is \code{PaymentFloor.envelope}.

For (iii), suppose $D$ fails at $S_t$. The reduction in \code{PaymentFloor.tightWindow} removes payments of cost at most eight until two requests remain or no such payment is possible. It gives a subtarget $B$ of size $b\ge2$ with $\peb(H,B)>S_t-8(t-b)=8b+L_t$ and, when $b>2$,
\[
 8b+3s(B)\le2n+1,\qquad 3\mid (n-s(B))\ \text{in case of equality}.
\]
Thus $b\le4$, since $b=5$ would force $n=21$, $s(B)=1$ and $3\mid20$. Hence $L_b\le L_t$, so $\peb(H,B)>8b+L_t\ge S_b$. If $b>2$, the same reduction gives $n\ge4b+4$ by the first estimate in this proof. In each case a tested subtarget has failed, a contradiction. This is \code{PaymentFloor.twentyOne}.
\end{proof}

There is a related restriction across diameters. Let $3\le d=\diam H$ and $n\le21$. Any ordinary failure contains a failing subtarget of size $b$ for which either $b=2$, or $S_b<S_{b-1}+2^d$, or the following table applies.
\[
\begin{array}{c|rrrr}
 (d,b)&(3,3)&(3,4)&(4,3)&(5,3)\\ \hline
 \text{necessary order at least}&16&20&18&21
\end{array}
\]
Indeed, choose a failing subtarget minimal under deletion. Unless the stack increment is less than $2^d$, a payment costing at most $2^d$ would leave enough to pay the rest. The estimate for the remaining case is \code{PaymentFloor.sharper}. At diameter three a decrease in $L_b$ is precisely the alternative left open by this argument. Part~(ii) of Theorem~\ref{thm:envelope} bounds the target prices by one common line, which can lie above a later stack price.

\subsection{Two distant requests on the original configuration}

Theorem~\ref{thm:matching} places a condition on every vertex of the graph. For a particular target we can often work with much less. In the next result only vertices holding pairs matter, and only distances to the actual requests enter.

\needspace{9\baselineskip}
\begin{theorem}\label{thm:joint}
Suppose $\diam H=3$, $n\le21$, and $|C|\ge S_t$. Let $D$ have size $t$ and suppose $C$ fails to meet $D$. Write $M=\max\{L_2,L_3,L_4\}$. In each of the following cases some vertex carrying a pair in $C$ is at distance three from two distinct vertices of $\supp D$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $t\ge4$ and $M\le L_t+4$.
\item $t=3$, $3n<2S_3+6$ and $S_2+4\le S_3$.
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose there is no such vertex. Call this the covering condition. It persists on passing to a subconfiguration and a subtarget. For any two different destinations still requested, every pile is within two steps of at least one of them.

For a stock $U$ with $3n<2|U|+6$, one of the two destinations can be paid at cost at most four. Otherwise the empty-intermediate count in Proposition~\ref{prop:surplus}, applied just to these two destinations, gives $2|U|+6\le3n$. This is the step \code{Mixed.cheap}.

Since a stack is affordable at $S_t$, there are at least two destinations. In (ii) the first payment leaves at least $S_2$ pebbles. The remaining target is either a double or a split covered by Theorem~\ref{thm:remote}(ii).

For (i), $2|C|+6\ge70>3n$, so again we can make the first payment. With $b=t-1$ requests left we have at least
\[
                8t+L_t-4\ge8b+M
\]
pebbles. We show by induction that $8b+M$ always suffices under the covering condition for $b\ge2$. For $b=2$ use $16+M\ge S_2$ and Theorem~\ref{thm:remote}(ii). A stack of size $b\ge3$ is affordable at $8b+M$ by the definition of $M$ and Theorem~\ref{thm:envelope}(i). Otherwise the unused stock $U$ satisfies
\[
              |U|\ge8b+M\ge S_2+8\ge n+10.
\]
Because $n\le21$, we have $2|U|+6>3n$. A payment of cost at most four therefore leaves at least $8(b-1)+M$ pebbles. Induction completes the delivery, a contradiction. The formal proof \code{JointDistance.obstruction} uses the stack specialization of \code{PaymentFloor.envelope}.
\end{proof}

This extends the demand-two conclusion about a single pile to higher demands under explicit price conditions. It allows vertices that are far from many others, and leaves open the case in which a pile really is distant from both requests.

\subsection{How many sites must contribute?}\label{sec:remainders}

A pile of eight pays a single request anywhere in diameter three. To understand what is left after spending such groups, it helps to know when two distant sites can send a pebble through the same neighbor of a destination.

\begin{lemma}\label{lem:shared}
Suppose $\diam H=3$, $t\ge1$ and $S_t\le8t+2$. If distinct sites $i,j$ are both far from $x$, some neighbor of $x$ is within distance two of both $i$ and $j$.
\end{lemma}

This also follows from~\cite[Theorem~13(b)]{CrossingFamily}. Take $k=L=2$ there, with stock $4e_i+4e_j$ and demand $e_x$. There is no full block of eight, so $u=1$ in that theorem. The stock supplies two half-blocks, $S_t\le8t+L$ and $3L+1=7<8$. Hence the two piles can pay $x$. Every leaf of a delivery tree has depth at least three, so all eight leaves are used at depth three. The last move must therefore come from a common relay as claimed. We give a weighted proof that will also apply to unequal piles.

\begin{proof}
Suppose otherwise. Place five pebbles at $i$ and $8t-3$ at $j$. Consider a delivery tree for $x$ using $a$ pebbles at $i$ and $b$ at $j$, with last move from $z$. Both sites are at least two steps from $z$, and at least one is three steps away. If $i$ is three steps away, the two input trees at $z$ give $a/8+b/4\ge2$ by the leaf weights. Otherwise $a/4+b/8\ge2$. In either case
\[
                              a+2b\ge16,
\]
since in the second case $2a+b\ge16$ and $a\le5$. The available weight is only $5+2(8t-3)=16t-1$. Thus the stock cannot pay $t$ at $x$, contrary to its size (\code{Mixed.Arc.gate}).
\end{proof}

\needspace{7\baselineskip}
\begin{theorem}\label{thm:remainders}
Let $\diam H=3$ and put $R(v)=C(v)\bmod 8$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item If $|C|\ge S_t$ and $C$ fails on a target $D$ of size $t\ge1$, then at least three vertices have $R(v)>0$.
\item If $x\ne y$, $|C|\ge S_2-1$ and $C$ fails on $e_x+e_y$, then at least three vertices have $C(v)>0$.
\end{enumerate}
\end{theorem}

Both assertions can also be deduced from pair amplification~\cite[Lemma~11]{AppozaiLarge} and the two-source bounds~\cite[Theorems~12--13 and the subsequent interval observation]{CrossingFamily}. We give direct proofs, using the separate double deliveries in~(ii).

\begin{proof}
For (i), allocate each group of eight at a site to one request, discarding any unused part of the group. Failure leaves a nonempty subtarget of size $b$ that $R$ cannot solve, with
\[
                  |R|+8(t-b)\ge S_t\ge8t.
\]
If $R$ is supported on at most two sites, $8b\le |R|\le14$, so $b=1$. Let $x$ be the remaining destination. If $R(i)\ge6$,~\eqref{eq:refund} with $m=3$ and $k=t-1$ gives $|R|+8(t-1)<S_t$, a contradiction.

Thus both counts are at most five and $S_t\le8t+2$. If both are at least four, we can pay $x$ directly from a site within distance two or combine two payments at the neighbor given by Lemma~\ref{lem:shared}. The only remaining counts are five at $i$ and three at $j$, with $S_t=8t$. We may take $i$ far from $x$. Then $j$ is within two steps of $x$, since otherwise a stock of $8t-1$ at $i$ and one at $j$ would require every leaf in a delivery of $t$ at $x$ to have depth three. The leaf at $j$ would have no sibling there. If $j=x$ or $j$ neighbors $x$, its three pebbles already suffice. At distance two from $x$, $j$ must neighbor $i$ by the single-pebble obstruction used to prove \code{Mixed.tightOrd}. Spend two at $i$ to put a fourth at $j$ and pay $x$. This proves~(i) (\code{Mixed.Arc.peel} and \code{Mixed.Arc.twoRemainders}).

For (ii), suppose the stock is confined to $i,j$, allowing one count to be zero. Since $|C|\ge15$, take $C(i)\ge8$. We may assume $C(j)\le7$, since otherwise the split is immediate. As in Proposition~\ref{prop:strong-small}, the two doubles can be paid separately. Write $A,B$ for the stocks used by two disjoint trees for $x$, and $U,V$ for those used for $y$, ordered so that
\[
           A(j)\le B(j),\qquad U(j)\le V(j),\qquad A(j)\le U(j),
\]
exchanging the terminals if necessary. If $A(i)\le U(i)$ then $A+V\le C$. Otherwise equality at $j$ between $A$ and $U$ would give $B+U\le C$. Thus
\[
                         U(i)<A(i),\qquad A(j)<U(j).
\]
We have $A(i)\le7$, since otherwise eight from $i$ could pay $y$ while $B$ pays $x$. Both terminals are far from $i$, since four from $i$ for one terminal fit beside the tree using less at $i$ for the other. Hence $A(j)>0$. Now $C(j)\ge2U(j)\ge4$, forcing both terminals to be far from $j$ as well. Otherwise four from $j$ would pay one terminal and eight from $i$ the other.

Each tree $T$ uses at least four disjoint initial pairs, so
$\floor{T(i)/2}+\floor{T(j)/2}\ge4$. Indeed, each of the four subtrees two levels below the root must contain a move and hence an initial pair. Thus $A(j)\ge2$, and the ordering forces $A(j)=2$, $U(j)=3$. Since $U(i)\le6$, we have $U(j)+2U(i)\le15$. Since $U(j)=3\le5$, the single-tree estimate \code{Mixed.Arc.toll} from the proof of Lemma~\ref{lem:shared} applies with the sites exchanged. Thus some neighbor of $y$ lies within two steps of both sites. Four pebbles from each site therefore pay $y$. They fit beside $A$, since $C(j)\ge6$ and $B(j)\le5$ gives $B(i)\ge4$. This proves~(ii) (\code{Mixed.Arc.fourPairs} and \code{Mixed.Arc.twoStrong}).
\end{proof}

\section{A first failure at demand three}\label{sec:separate}

On $G$ a split costs more than a double, but the obstruction disappears as soon as the demand increases. We now reverse the order of these phenomena. So success at demand two does not imply success at every demand on the same graph. Whether $n_{\mathrm{any}}<n_2$ remains open.

\begin{theorem}\label{thm:142}
There is a graph $J$ on $142$ vertices with terminals $x,z$ such that
\[
 \max_{u\ne v}\peb(J,e_u+e_v)\le8{,}982<9{,}017\le\peb_2(J),
\]
\[
 \peb_3(J)\le12{,}450<12{,}609\le\peb(J,e_x+2e_z).
\]
Thus $J$ satisfies even the strong inequality at demand two, and first fails the ordinary inequality at demand three.
\end{theorem}

\paragraph{Construction.}
Use two terminals $x,z$ and eight sources. The sources are two distinguished vertices $a,b$ and six vertices $c_{ij}$ in a $2$ by $3$ array. Partition the sources in two ways. The $x$-partition consists of $\{a\},\{b\}$ and the two rows. The $z$-partition consists of $\{a,b\}$ and the three columns. Each unordered pair of parts of either partition gives a separate lane. Its source set is the union of the two parts.

Make each of the twelve lanes a path on eleven new vertices, at levels $1$ to $11$. Join its first vertex to its source set and its last vertex to the corresponding terminal. The $x$-lane with source set $\{a,b\}$ also ends at $z$. The three $z$-lanes for pairs of columns also end at $x$. Make the twelve vertices at each level a clique. These are all the edges. This gives $8+2+12\cdot11=142$ vertices.

\begin{proof}[Proof of Theorem~\ref{thm:142}]
For the two lower bounds use the following stocks, with no pebbles elsewhere.
\[
\begin{array}{c|rrr|r}
 \text{target}&a&b&\text{each }c_{ij}&\text{total}\\ \hline
 2e_x&1{,}639&4{,}095&547&9{,}016\\
 e_x+2e_z&1{,}891&6{,}931&631&12{,}608
\end{array}
\]

\smallskip\noindent\emph{Counting pairs at the sources.}
For a source stock $C$ put $\bar C(v)=2\floor{C(v)/2}$. Thus a source contributes only its complete pairs. For a lane with source set $P$ use the score
\[
           w_C(P)=|\bar C|+\sum_{v\in P}\bar C(v).
\]
Extend the score to an arbitrary configuration by adding the weight of the pebbles off the sources. At level $j$ each pebble has weight $2^j$, doubled on the chosen lane. A terminal pebble has weight $2{,}048$.

No move increases the score. Leaving a source removes a whole pair, worth four if the source lies in $P$ and two otherwise. Only sources in $P$ can enter the chosen lane directly. Entering a source increases its rounded count by at most two and hence its score by at most four, while the two pebbles spent at level one weigh at least four. On all remaining edges the larger weight is at most twice the smaller. Thus a payment ending on the chosen lane needs initial score at least $8{,}192$, the cost just before the last move. In the weights for any other lane it needs at least $4{,}096$.

Separate a proposed delivery into $q$ disjoint payments, where $q=2$ or $3$, and choose their last lanes with source sets $P_1,\ldots,P_q$. Since $\overline{C_1+C_2}\ge\bar C_1+\bar C_2$, the score of the whole stock dominates the sum of the payment scores. For $P_i$ the $i$th payment costs at least $8{,}192$ and each other payment at least $4{,}096$. Enlarging $P_i$ to the union of all the source sets can only increase the initial score of each payment. Hence
\[
 w_C(P_i)\ge4{,}096(q+1)\quad(1\le i\le q),\qquad
 w_C\Big(\bigcup_i P_i\Big)\ge8{,}192q.
\]
For the first stock the rounded entries are $1{,}638$, $4{,}094$ and six copies of $546$, totaling $9{,}008$. Each chosen lane must contain rounded mass at least $12{,}288-9{,}008=3{,}280$ in its source set. Among lanes ending at $x$ and omitting $b$, those from the $x$-partition have rounded source mass at most $3{,}276$ and the three shared column lanes have $2{,}184$ each. Thus each choice contains $b$ and just one of the three blocks $\{a\}$, row one and row two. Each block weighs $1{,}638$. Two choices leave out a whole block, so the union score is at most
\[
           2\cdot9{,}008-1{,}638=16{,}378<16{,}384.
\]
For the second stock the rounded entries are $1{,}890$, $6{,}930$ and six copies of $630$. The requirement is $16{,}384-12{,}600=3{,}784$. Among lanes ending at $x$ and omitting $b$, those from the $x$-partition have rounded source mass at most $3{,}780$ and the three shared column lanes have $2{,}520$ each. Hence the chosen $x$-lane covers at most one row. Each chosen $z$-lane covers at most one column, since two columns weigh only $2{,}520$. A row and two columns miss at least one cell, as in Figure~\ref{fig:array}. The union score is at most
\[
           2\cdot12{,}600-630=24{,}570<24{,}576.
\]
These strict inequalities prove the two losses. The formal proof uses \code{Shield.Parity.laneBill} for the rounded score. For the first stock it permits an extra unit at $b$ in the upper estimate, raising $9{,}008$ to $9{,}009$ and $16{,}378$ to $16{,}380$, still short of $16{,}384$. The checks \code{Shield.break2} and \code{Shield.break3} cover all $9^2$ and $9\cdot7^2$ ordered lane choices, including repetitions.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,
  band/.style={rounded corners=3pt,line width=.65pt},
  arraytext/.style={font=\small,text=TPink},
  misscell/.style={circle,draw=TPred,text=TPred,fill=TPred!5,minimum size=8.3mm,inner sep=0pt,line width=.95pt,font=\small}]
\foreach \offset/\kind in {0/1,5.00/2,10.00/3}{
 \begin{scope}[xshift=\offset cm]
 \ifnum\kind=1
  \node[fhead,text=TPteal] at (0,1.76) {One $x$-lane};
 \fi
 \ifnum\kind=2
  \node[fhead,text=TPochre] at (0,1.76) {Two $z$-lanes};
 \fi
 \ifnum\kind=3
  \node[fhead] at (0,1.76) {Combined};
 \fi
 \ifnum\kind>1
  \foreach \x in {-1.23,0}
   \path[band,fill=TPochre!10,draw=TPochre] (\x-.47,-1.13) rectangle (\x+.47,1.13);
 \fi
 \ifnum\kind=3
  \path[band,fill=TPteal!11,draw=TPteal,fill opacity=.78] (-1.84,.12) rectangle (1.84,1.06);
 \fi
 \ifnum\kind=1
  \path[band,fill=TPteal!11,draw=TPteal] (-1.84,.12) rectangle (1.84,1.06);
 \fi
 \foreach \i/\j/\x/\y in {1/1/-1.23/.59,1/2/0/.59,1/3/1.23/.59,2/1/-1.23/-.59,2/2/0/-.59}
    \node[arraytext] at (\x,\y) {$c_{\i\j}$};
 \ifnum\kind=3
    \node[misscell] at (1.23,-.59) {$c_{23}$};
 \else
    \node[arraytext] at (1.23,-.59) {$c_{23}$};
 \fi
 \end{scope}}
\node[ftext,text=TPteal] at (0,-1.55) {One row};
\node[ftext,text=TPochre] at (5,-1.55) {Two columns};
\node[ftext,text=TPred] at (10,-1.55) {One cell missed};
\end{tikzpicture}
\caption{Coverage of the six array sources in the second stock. A lane meeting the $3{,}784$-pebble requirement covers at most one row for $x$ or one column for $z$. Even with distinct columns, the three lanes miss a cell, here $c_{23}$. Its $631$ pebbles contribute $630$ after rounding. Sources $a,b$ lie outside the array.}\label{fig:array}
\end{figure}

\smallskip\noindent\emph{Payments along a lane.}
A stock of size $M$ contains at least $\ceil{(M-142)/2}$ disjoint pairs, counted separately at each vertex. To deliver along a path to one end, a pebble $d$ edges along the path from that end counts as $2^{-d}$. The integer part of the sum can be delivered. Indeed, move pairs inward starting at the far end. The lost fractions sum to less than one, since at most one pebble remains at each positive distance. In particular contributions along a lane can be combined before rounding, as in the definition of \code{Shield.Budget}.

Any nonterminal can receive $t$ pebbles from $2{,}048t+10$ pairs. First consider a vertex on a lane. Each interior pair can place a pebble on this lane at its own level. Each of the eight sources and two terminals with $q$ pairs can place at least $\floor{q/2}$ pebbles at its end of the lane, using a lateral move if necessary. Thus at least $1{,}024t$ pebbles are available on the lane. For an endpoint they are at distance at most ten. For a strict interior destination, one of the two sides, including the destination, has at least $512t$ pebbles within nine steps.

For a source choose an incident lane ending at both terminals. Such a lane exists for every source. Each interior or terminal pair puts a pebble on the lane. Count in units of one pebble at level eleven, moving toward the source. The $q$ pairs at any source contribute at least $1{,}024\floor{q/2}\ge q-1$ units at level one. We therefore have at least $2{,}048t$ units, enough to reach the source $t$ times. This proves the nonterminal bound $4{,}096t+162$ of \code{Shield.ordinaryBound}.

\smallskip\noindent\emph{Three at one terminal.}
From $12{,}450$ pebbles we have at least $6{,}154$ pairs. If either terminal has six pairs, use a lane ending at both terminals to transfer three pebbles if needed. Otherwise discard at most ten terminal pairs. Retain $6{,}144$ pairs, grouping them by the four parts of the chosen partition. Count interior pairs as pairs at $a$, since each can place a pebble on any lane at its own level.

We divide the pairs into three groups of $2{,}048$, each using at most two parts. Take all of a smallest part and complete the group from a largest part. This works since the two middle parts together have size at most twice the largest, so the smallest and largest together have size at least $2{,}048$. With three parts left and total $4{,}096$, repeat the same operation. The last two parts supply the third group. Each group can be sent along a lane whose source set covers its parts. It supplies at least $2{,}048$ units at level one, enough for one pebble at the terminal. This proves the upper bound in \code{Shield.stack3}.

\smallskip\noindent\emph{Two distinct destinations.}
From $8{,}982$ pebbles we have at least $4{,}420$ pairs. Two nonterminals need at most $2\cdot2{,}058$ pairs. For one terminal and one nonterminal, pay the terminal first. Two pairs on either terminal suffice. Otherwise put those at most two pairs aside and group the four parts of the partition into two blocks of two parts each. One block contains at least $2{,}048$ pairs. Use just that many for the terminal. The nonterminal can still be paid.

It remains to pay $x$ and $z$. If either has four pairs, one pebble can stay and one can be sent to the other terminal. Otherwise discard the terminal pairs and retain $4{,}410$ pairs. Count interior pairs at $a$ in both partitions. Choose an $x$-lane and a $z$-lane containing at least $1{,}764$ pairs each in their source sets, with at most $588$ pairs outside the union. To see that this is possible, let $R$ be the array total and $P=4{,}410-R$ the total at $a,b$.

If $R\ge1{,}764$, take both rows for $x$. For $z$ take $\{a,b\}$ and any column that brings the total to at least $1{,}764$. If no column works then $3P+R<3\cdot1{,}764$, so $P<441$. Take any two columns for $z$. They contain more than $4{,}410-1{,}764=2{,}646$ pairs and the union misses only $P$.

If $R<1{,}764$, take the heavier of $a,b$ and a heavier row for $x$, obtaining at least half the total. For $z$ take $\{a,b\}$ and a column containing a largest entry of the lighter row. At most two thirds of that row are missed, hence at most $588$ pairs.

For each lane score a pair twice in its source set and once elsewhere. The two individual scores are at least $6{,}174$ and the union score is at least $8{,}232$. We can allocate the pairs disjointly to score at least $4{,}114$ on each lane. If one lane has $2{,}058$ pairs exclusive to its source set, give it that many and give the rest to the other lane. The other score drops by only $2{,}058$. Otherwise give each lane its exclusive pairs, scoring at most $2\cdot2{,}057=4{,}114$ on each. The remaining pairs have equal value on either lane, so the sum of the allocated scores will be the union score. Add pairs to the first lane until its score is $4{,}114$ or $4{,}115$, and give the rest to the second.

A pair at a source of the chosen lane puts one pebble at level one. For each of the other sources with $q$ allocated pairs, obtain $\floor{q/2}$ pebbles there by a lateral move. Interior pairs contribute at least one level-one unit apiece. Even losing one score unit per source to rounding leaves at least $(4{,}114-8)/2>2{,}048$ units per lane. This pays both terminals. The selection, division and delivery arguments are \code{Shield.choice}, \code{Shield.distribute} and \code{Shield.worthPay}. The conclusion for pairs is \code{Shield.pairOK}, and the full result is \code{Shield.Parity.separation}.
\end{proof}

The gap at demand three is at least $12{,}609-12{,}450=159$ (\code{Shield.Parity.gap}). Neither the exact thresholds on $J$ nor minimality of its order is needed here.

\needspace{8\baselineskip}
\section{Formal verification}\label{sec:verify}

We formalized every numbered theorem, proposition, lemma and corollary in Lean~4.36.0. The supplement lists the Lean theorems that state each of them. The comparisons with the literature, the figures, the counts in Table~\ref{tab:checks} and some remarks between the numbered results are not part of the formalization. The project has one import root. Its single proof export contains $564$ selected theorems together with all declarations on which their statements and proofs depend.

For each selected theorem we printed its type and checked its axioms. The only axioms used are \code{propext}, \code{Classical.choice} and \code{Quot.sound}. Two clean builds on the same computer, the second from the source archive in the supplement, produced identical statements and byte-for-byte identical exports. These tests establish reproducibility on that computer. Independent replay of this export and the separate comparison of formal statements remain pending.

The proofs of Theorems~\ref{thm:graph}, \ref{thm:profile} and~\ref{thm:142} are given in the text, with the finite certificate of Lemma~\ref{lem:cover} for the upper bounds on $G$. For Lemmas~\ref{lem:small} and~\ref{lem:jump}, Theorems~\ref{thm:order}, \ref{thm:two}, \ref{thm:strong-orders}, \ref{thm:remote} and~\ref{thm:matching}, Propositions~\ref{prop:ten-diameter}, \ref{prop:far-piles} and~\ref{prop:short-paths}, and inequality~\eqref{eq:all-stacks}, the text gives the main reductions. Parts of these arguments are carried out only in Lean. Other proofs cite individual formal lemmas by name.

The supplement (\url{https://github.com/wlundberg/target-pebbling-22}) contains the proof files, instructions for building and checking them, a guide to each numbered statement and an index of the formal names. It also contains the payment lists and the integer checker for Lemma~\ref{lem:cover} and the edge lists of $G$ and $J$. The proof export \code{proof-export-22.jsonl} has the SHA-256 digest
\begin{center}
\footnotesize\texttt{049e45eb7c693b06613addfe0edb7130f65db482e3f909bc4ca59ccd06148c61}.
\end{center}

With the labels of Figure~\ref{fig:graph}, \code{Strict.counterexample22} verifies the prices $47$ and $48$. The theorem \code{Strict.fullProfile} identifies $D_*$ as the unique exception over all demands. The order bounds are \code{Smallest.interval12} and \code{Smallest.intervalStrong}. Lemma~\ref{lem:far} is \code{SectionSeven.farLayer}, Lemma~\ref{lem:cone} is \code{SectionSeven.farStock}, and Corollary~\ref{cor:114} is \code{SectionSeven.minimum114}.

\section{Further questions}

The order bounds leave ten possible orders below our example. Theorems~\ref{thm:order} and~\ref{thm:strong-orders} give
\[
  12\le n_{\mathrm{any}}\le n_2\le22,\qquad
  12\le n_2^{\mathrm{s}}\le n_2\le22.
\]
The minima can differ from $n_2$ only through a first failure at higher demand or a split tying the hardest double stack. Corollary~\ref{cor:114} bounds the ordinary test by demand $114$. We leave the minimum order for strong failures above demand two open.

These bounds and the diameter alternatives partly answer Question~7.1 of~\cite{Lundberg2026}. We do not settle Questions~7.2 and~7.3 there on the largest ratio and on restricted graph classes. Below, $n$, $S_t$, $A_t$ and piles are as in Section~\ref{sec:diamthree}.

\needspace{9\baselineskip}
\begin{problem}
Does every graph of diameter three satisfy the ordinary inequality for all positive demands? By Theorem~\ref{thm:eighteen}, a graph with $S_2\le18$ could fail only if $A_2>S_2$ and $S_t=8t+2$ for every $t\ge2$. Can a split fail with $18$ pebbles on such a graph? If the first failure occurs at demand $t\ge3$, then $S_2\ge19$, with $S_t-S_{t-1}\le7$ when $S_2=19$. By Theorem~\ref{thm:remainders}, every failing stock at the stack threshold has at least three sites whose counts are nonzero modulo eight. If $n\le29$ and a stock of at least $S_2$ pebbles fails to put one pebble at each of two distinct vertices, some pile is at distance at least three from both by Theorem~\ref{thm:remote}.
\end{problem}

\begin{problem}
Can a graph of diameter three violate the strong inequality at demand two? In view of Proposition~\ref{prop:contacts} it must contain four vertices inducing exactly one edge. By Theorem~\ref{thm:remainders}, any stock of $S_2-1$ failing on the split must occupy at least three sites.
\end{problem}

\begin{problem}
Can $n_2^{\mathrm{s}}<n_2$? Equivalently, on a graph of order less than $n_2$, can a split pair tie the most expensive double stack? By Theorem~\ref{thm:strong-orders} such a graph would have at least twelve vertices.
\end{problem}

\begin{problem}
What are $n_{\mathrm{any}}$ and $n_2$? Can a graph of order less than $22$ fail the ordinary inequality first at a demand greater than two?
\end{problem}

\begin{problem}
Which graphs occur as $F_{\peb_2(H)}$ for some graph $H$? If $F_{\peb_2(H)}$ contains a triangle, what is the least demand $t>2$ at which $\peb(H,t)=\peb_t(H)$ can fail?
\end{problem}

\needspace{6\baselineskip}
\section*{AI Declaration}
William Lundberg initiated and directed this research, with assistance from AI tools in developing the counterexample and its proof. The author takes full responsibility for this paper and its supplementary materials.

\AddToHook{cmd/bibitem/before}{\interlinepenalty=10000\raggedright}
\bibliographystyle{alpha}
\bibliography{references}

\end{document}